\documentclass[11pt,a4paper]{article}
\usepackage[width=154mm,height=241mm,headheight=15pt,headsep=6.2mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,array,fancyhdr,needspace,placeins}
\usepackage{tikz}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\newcommand{\papertitle}{First atoms and label orders in lexicographic shellability}
\newcommand{\running}{First atoms and label orders}
\hypersetup{pdfauthor={Zelin Li},pdftitle={\papertitle}}
\allowdisplaybreaks[1]
\newtheoremstyle{statement}{7pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.12}
\newcommand{\rk}{\rho}

\newcommand{\eps}{\varepsilon}
\newcommand{\sub}{\preccurlyeq}

\newcommand{\fl}[1]{\mathsf{#1}}
\newcommand{\uh}{\widehat{1}}
\newcommand{\ul}{\widehat{0}}
\newcommand{\cov}{\lessdot}
\newcommand{\Aa}{\mathrm{A}}

\newcommand{\pr}{\mathop{\mathrm{P}}\nolimits}
\newcommand{\Qs}{Q_{\mathrm S}}
\newcommand{\Qd}{Q_{\mathrm D}}
\newcommand{\newset}{N}
\newcommand{\oldset}{O}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\wrs}[3]{\href{https://worldresearchstate.com/research/papers/WRS-P#1/v/#2/}{WRS-P#1, v#3}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries First atoms and label orders\\[.1em]in lexicographic shellability\par}
\vspace{.7em}
{\large\href{https://orcid.org/0009-0009-7998-3962}{Zelin Li}\par}
\vspace{.15em}
{\small\itshape School of Mathematical Sciences, South China Normal University\par}
{\small\href{mailto:20232221104@m.scnu.edu.cn}{\texttt{20232221104@m.scnu.edu.cn}}\par}
\end{center}

\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em}\item[]\small
\textbf{Abstract.}
We construct a graded CL-shellable lattice of rank four for which
no fixed rule on two consecutive edges selects a unique increasing
chain in each interval. Every entry of its flag $h$-vector is
positive. In every interval, any prescribed maximal chain can come
first in a recursive atom ordering. This gives a graded separation
of CC from EC and of CR from ER. Rank four is best possible for
separating CC from EC among finite bounded graded posets.
For two families built from a
connected graph, the obstruction is exact. An $R$-labeling exists
precisely when the graph has at most one cycle, in which case there
is an integer EL-labeling.

We also characterize EL-shellability with partially ordered labels
by root-independent generalized recursive atom orderings. An
example with a root-independent recursive atom ordering and an
interval of the Dyck pattern order both require nontotally ordered
EL labels. The Dyck interval has no root-independent recursive
atom ordering. A Schröder interval admits every choice of first
chain and has an EL-labeling only in the opposite order.
\end{list}
\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em}\item[]\small
\emph{Keywords.} Lexicographic shellability, recursive atom
ordering, flag $h$-vector, pattern poset.\\
\emph{2020 Mathematics Subject Classification.} 06A07, 05E45.
\end{list}

\section{What must be independent of the root?}\label{sec:intro}
Suppose that at each step of a saturated chain we may use its
entire history to choose the next label. Can we replace this
information by a table, indexed by two consecutive edges, which
simply says whether that pair rises? We ask only that each interval
have exactly one maximal chain rising at every step. Even a table
with this single requirement can fail to exist.

\begin{theorem}\label{thm:angle}
There is a graded CL-shellable lattice of rank four with $60$
elements and no $R$-labeling, even with an arbitrary binary
relation. In each interval every maximal chain is first in some
recursive atom ordering of that interval. All entries of the flag
$h$-vector of the lattice are positive.
\end{theorem}

The first chain takes the first atom at each successive visit.
The ordering may be chosen afresh for the specified interval
and chain. We make no simultaneous prescription at other
branches.

An $R$-labeling assigns labels to cover edges. The relation on
labels determines which consecutive pairs rise. This is equivalent
to the table above, called a \emph{triple assignment}
\cite[Definition~2.3 and Proposition~2.4]{ER}. In one direction use
the relation on the labels. In the other give all cover edges
distinct labels and declare just the indicated pairs to be rises.
On a graded poset taking transitive closure even gives a strict
partial order without changing a single test, since every step
of the generating relation increases the rank of the lower end
by one.

Theorem~\ref{thm:angle} addresses four questions about
root dependence.
\begin{itemize}
\item Lacina and Stadnyk \cite[\S7]{LS} ask for a graded
CC-shellable poset which is not EC-shellable. CL gives CC,
whereas in an EC-labeling the topological ascents would give
just such a table. We show that this separation first occurs
in rank four.
\item González D'León and Hallam \cite[\S3, p.~8]{GH} ask
whether CR implies ER. The increasing chains in rooted intervals
of a CL-labeling give CR. An ER-labeling would give an
$R$-labeling. Thus the implication fails even for lattices.
\item Ehrenborg and Readdy \cite[\S5(i)]{ER} ask for a lattice
with positive flag $h$-vector and no $R$-labeling.
We give also a short disconnected example for the question
alone. The lattice in Theorem~\ref{thm:angle} retains
CL-shellability.
\item Li \cite[final remark, p.~8]{Li1} asks whether a poset
can be CL-shellable but not EL-shellable when the order of
each pair of atoms in every principal upper interval can be
reversed by choosing different recursive atom orderings.
Here we can prescribe either atom first, together with an
entire continuation.
\end{itemize}

The proof uses two incident edges of an ordinary graph.
Direct each edge toward the endpoint selected in its interval
to the top. At most one edge can point away from a given vertex.
For each of two constructions this necessary condition is also
sufficient, even for integer EL labels
(Theorem~\ref{thm:graph-family}).

We next ask what is needed to recover edge labels when a
lexicographic condition is imposed. We follow
Björner and Wachs \cite[\S5]{BWI}. For EL the labels form a
poset. We use the same order to test rises and to compare label
words lexicographically. Distinct edges may have equal labels.
We treat strict and weak rises separately, with the same
conclusions. Theorem~\ref{thm:criterion} expresses the answer
entirely in terms of the first atoms of intervals.

For orientation, the first three rows below concern prescribed
choices of middle elements on two-step intervals of a finite
graded poset. Assume they select a unique chain in each interval.
Section~\ref{sec:graphs} constructs the graphs in the last column.
The last two rows allow a root, the chain leading to the edge.
They concern existence on bounded posets without prescribed
choices. A topological ascent means strict lexicographic priority
on the corresponding two steps.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Rule & Rise test & Lexicographic test & Criterion\\
\midrule
EL & poset & same poset & $R$ acyclic\\
EL, total & total order & same order & $T$ acyclic\\
EC & topological & total order & $C$ acyclic\\
CL & poset & same poset & recursive atom order\\
CC & topological & total order & Proposition~\ref{prop:arcs}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Two pattern intervals}
Two further examples use scattered subword containment, denoted
by $\sub$. A match preserves letters and order, and may skip any
letters. Take words on $U,D,H$ with as many $U$'s as $D$'s
and at least as many $U$'s as $D$'s in each prefix.
Deleting the $H$'s leaves a Dyck word. With $H$ allowed this
is the large Schröder pattern order of \cite{CF}, equivalently
the ordinary Motzkin pattern order of \cite{BBCF}. Changing
the horizontal length of $H$ leaves every comparison unchanged.
With $H$ forbidden we have the Dyck pattern order
\cite{BBF,BCFS}. We always count distinct words. A word of
rank $k$ has $k$ letters in $\{U,H\}$.

\begin{theorem}\label{thm:free}
The interval
\[
       \Qs=[\eps,\fl{U(HUD)^4D}]
\]
has rank nine and $756$ elements. It is CL-shellable and has no
EL-labeling. For every $x$ and every atom $a$ of $[x,\uh]$,
there is a recursive atom ordering of $[x,\uh]$ beginning with
$a$. In every subinterval any maximal chain can be first.
The opposite poset $\Qs^{\mathrm{op}}$ admits an EL-labeling.
In particular $\Qs$ admits an $R$-labeling.
\end{theorem}

Thus for any two atoms we can put either one first. The choice
can be made separately for each request. Even specifying the
first two atoms together can fail. A graded poset with an
EL-labeling only in the opposite order already appears in
Lacina and Stadnyk \cite[Theorem~3.1 and Figure~3]{LS}.
Their example has no CL-labeling. Here the same directional
distinction occurs together with freedom to prescribe the
first chain in a word interval.

\begin{theorem}\label{thm:labels}
The interval
\[
       \Qd=[\fl{UUUDDD},\fl{U(UD)^8D}]
\]
has rank six and $424$ elements. It admits an EL-labeling.
It admits neither an EL-labeling with totally ordered labels
nor a root-independent recursive atom ordering.
\end{theorem}

Kozlov \cite[Remark~12.12, p.~219]{KBook} asks whether one
can always use integers as EL labels. On a finite poset any
total order on the labels used embeds into the integers, with
ties preserved. Thus Theorem~\ref{thm:labels} gives a negative
answer. In the convention of \cite[Definition~12.8]{KBook},
take the proper part of the example and restore the two
endpoints when labeling. Use strict rises. Kozlov's comparison
requires a first unequal entry, whereas we also put a proper
prefix first. In these graded examples all competing words
have the same length. Our construction
even gives distinct labels to distinct edges, hence distinct
label words on maximal chains. An extension of a particular label order can
introduce additional rises, as discussed in
\cite[Remark~2.5]{LS}. A four-element example is formalized
in \cite[LabelingTheory]{DM}. In our example, even changing all labels
and allowing ties cannot produce a totally ordered solution.
This contrasts with the integer-label theorem for CL-shellability
\cite[Corollary~5.12]{BWI}, where labels can depend on the root.

\begin{theorem}\label{thm:ring}
There is a bounded graded poset of rank five with $46$ elements
that admits a root-independent recursive atom ordering but no
EL-labeling with totally ordered labels.
\end{theorem}

Section~\ref{sec:ring} gives a direct proof by forcing three
strict comparisons in a cycle. The two pattern intervals are
given by their endpoints. We specify the rank-five example by its covers.

\subsection{Orders on the labels}
Theorem~\ref{thm:labels} contradicts the general implication
in Lemma~8 of Li's preprint \cite[p.~4]{Li1} under Definition~2
there and the label-poset convention above. The difficulty is
choosing refinements compatible with \emph{every} incoming
root. Section~\ref{sec:hand} exhibits the conflict. For totally
ordered labels the implication holds. We address the lemma
in this preprint, without inferring changes in the published
version \cite{LiP} or drawing conclusions about either of
Li's individual examples from this issue.

There is also a distinction of direction. The abstracts of
\cite{Li2,LiJ} state an equivalence. Lemma~1.1 there states
sufficiency of a root-independent recursive atom ordering.%
\footnote{The dissertation abstract \cite{LiT} also states
an equivalence. We do not infer a labeling convention from
the abstract.}
In this comparison we use the standard RAO convention
$z\le y$ in Definition~2.2(2) of \cite{Li2,LiJ}, as in
\cite[Definition~6]{Li1}.\footnote{The printed $z<y$ would exclude
even the rank-two diamond. In part~(1) of that definition
an atom is to cover an earlier atom. For the graded examples
here this is equivalent to lying above it, as in
\cite[Definition~4.2.1]{Wachs}.} Our Corollary~\ref{cor:orders}
gives an independent proof for poset-valued labels.
Section~2 of \cite{Li2,LiJ} introduces weak rises for labels
in a poset and then a fixed linear extension for lexicographic
comparison. With these two tests the EL-labeling in
Theorem~\ref{thm:labels} still works, so necessity still fails.
One may separately ask about using the extension for
both tests. Then necessity holds and
Theorem~\ref{thm:ring} disproves sufficiency. None of our examples concerns the particular
lattices in \cite{Li2,LiJ}.

For finite graded posets, Theorem~\ref{thm:mixed} identifies
the mixed convention, allowing relabeling, with EC.
Using the linear extension for both tests amounts to taking
totally ordered labels.

\subsection{The role of first atoms}
Theorem~\ref{thm:criterion} reduces the search for a label poset
to one local permutation at each vertex. The condition on first
atoms amounts to root independence in the generalized recursive
atom orderings of Hersh and Stadnyk \cite{HS}. Our main step is
to realize the first atoms by actual edge labels. The order
on labels must be transitive without introducing extra rises.
We record which incoming edges may precede each outgoing edge
on a rising chain. These same sets detect whether one can
preserve all first atoms while imposing the additional
priority required for a recursive atom ordering. This extra
priority is necessary for totally ordered EL-labels, but the
$46$-element example shows that it is insufficient.

The pattern intervals provide a setting where the two tests,
with and without the extra priority condition imposed by total
labels, give different answers. Li \cite[\S9]{LiD} asks about
CL- and EL-labelings of the literal Dyck pattern poset. The
companion paper \cite[Proposition~3.10 and Example~3.11]{Comp}
tests the first atoms of a particular shelling. An obstruction
to those choices can occur even on an EL-shellable interval.
Here the question is whether \emph{any} labeling works.
The homology calculations and orders on sets of
positions in \cite{HeD,HeS} also concern a different question.
Both interval proofs here are independent of those results. In
particular our obstruction in $\Qs$ applies to every interval
containing it as an interval, even when a shelling is known.
Unless the opposite order is specified, labels are read from
shorter to longer words.

\section{A characterization by first atoms}\label{sec:first}

Write $x\cov z$ for a cover, $\Aa(x)=\{z:x\cov z\}$ and
$\Aa(x,y)=\{z\in\Aa(x):z\le y\}$. All posets in this section
are finite. For the standard shellability terminology we take
the poset to be bounded. The edge-labeling criterion itself
requires neither bounds nor a grading.

An \emph{EL-labeling} assigns a label $\lambda(x,z)$ to each
cover. In each interval $[x,y]$ exactly one saturated chain from
$x$ to $y$ must be rising. Its label sequence must strictly precede
the label sequence of every other such chain lexicographically.
Compare at the first unequal entry in the label poset, with a
proper prefix preceding its extension. In the strict convention
successive labels must satisfy $<$ for a rise, and in the weak
convention they must satisfy $\le$. A CL-labeling allows the
label of an edge to depend on the saturated chain from $\ul$
to its lower end, called the \emph{root}. The two requirements
then hold for each interval with each fixed root at its bottom.

\subsection{The test}
For each $x$, choose a strict linear order $<_x$ on $\Aa(x)$.
For $x<y$ put
\[
             F(x,y)=\min\nolimits_{<_x}\Aa(x,y).
\]
This uses the same list at $x$ for all upper bounds $y$ and
all roots. Consider the following condition.
\begin{equation*}\tag{F}\label{eq:F}
  x\cov z<y,\quad w=F(z,y)
  \qquad\Longrightarrow\qquad
  \bigl(F(x,w)=z\;\Longleftrightarrow\;F(x,y)=z\bigr).
\end{equation*}
One implication is automatic. If $z$ comes first up to $y$,
it comes first up to every $w$ between $z$ and $y$.

For $x\cov z$, partition the covers of $z$ into two sets,
called old and new relative to this incoming edge:
\[
 \oldset_x(z)=\{w\in\Aa(z): F(x,w)\ne z\},\qquad
 \newset_x(z)=\{w\in\Aa(z): F(x,w)=z\}.
\]
Thus an old cover lies above an earlier atom at $x$. The
additional condition we will need is
\begin{equation*}\tag{P}\label{eq:P}
       w<_z v\qquad
       (x\cov z,\ w\in\oldset_x(z),\ v\in\newset_x(z)).
\end{equation*}

\begin{theorem}\label{thm:criterion}
A finite poset admits an EL-labeling if and only if there are
orders $<_x$ satisfying \eqref{eq:F}. Either convention on rises
gives this characterization, and one may use a distinct label
for every edge. If a totally ordered EL-labeling exists, there
are orders satisfying both \eqref{eq:F} and \eqref{eq:P}.
\end{theorem}

In particular a certificate for existence with a label poset
can be as small as one list of the outgoing edges at each vertex.
For the negative part of Theorem~\ref{thm:free} we will use
\eqref{eq:F} only on intervals of rank three. For the negative
parts of Theorem~\ref{thm:labels} we will use only \eqref{eq:P}.

\subsection{From labels to orders}
We include the first-edge argument of \cite[Lemma~5.3]{BWI}
to specify the role of incomparable labels and ties.
Let $x\cov z$ start the rising chain to $y$. If
$t\in\Aa(x,y)$ and $t\ne z$, then
\begin{equation}\label{eq:strict}
                     \lambda(x,z)<\lambda(x,t).
\end{equation}
Indeed, compare with the edge to $t$ followed by the rising
chain from $t$ to $y$. Each chain has a second edge. If the
first labels tied, the second label on the first chain would
be at most the second label on the competitor. This would make
the competitor rising as well. The remaining possibility for
strict lexicographic precedence is \eqref{eq:strict}.

Order the edges out of each vertex by extending their strict
label comparisons to a linear order. Thus $F(x,y)$ starts the
rising chain. For $x\cov z\cov w$ the two labels rise exactly
when $F(x,w)=z$. In fact a rising pair is itself a rising chain,
and if the rising chain begins with $z$, the cover $z\cov w$
forces its second edge. This works even if other chains from
$x$ to $w$ have different lengths.

Now take $x\cov z<y$ and prepend $x\cov z$ to the rising chain
from $z$ to $y$. The only possible failure of a rise is at $z$.
This gives \eqref{eq:F}. If the label set is totally ordered,
the two outgoing labels at $z$ leading to $w\in\oldset_x(z)$
and $v\in\newset_x(z)$ satisfy, in the strict convention,
\[
             \lambda(z,w)\le\lambda(x,z)<\lambda(z,v).
\]
For weak rises the first comparison is strict and the second is
weak. Either way $w<_z v$, proving \eqref{eq:P}.

\begin{remark}\label{rem:hybrid}
If one uses a separate linear extension for lexicographic
comparison while testing rises in the original partial order,
inequality~\eqref{eq:strict} can fail. In a diamond, take label
sequences $(a,b)$ and $(a,c)$, with $a<b$ the only strict
comparison. The extension $a<b<c$ puts the sole rising chain
first despite a tie on the first edges. The same diamond
works for the digraph convention of Björner and Wachs
\cite[Remark~5.14, pp.~1317--1318]{BWI}. Take only the arcs
from $a$ to $b$ and from $b$ to $c$, testing both rises and
strict priority at the first unequal entry by arcs. There is
no arc from $a$ to $c$. The EL obstructions here concern the
stated poset conventions. See Section~\ref{sec:mixed} for the
effect of relaxing transitivity.
\end{remark}

\subsection{The label poset}
The converse is the point where using the full order $<_x$ on
edges leaving $x$ would be too strong. Section~\ref{sec:dual}
gives a concrete instance with a list of three covers. Associate to $x\cov z$
the set of incoming edges that should rise into this edge,
recorded by their lower ends
\[
                   I(x,z)=\{p:p\cov x,\ F(p,z)=x\}.
\]
For instance, if $p$ belongs to $I(x,z)$ but not to $I(x,t)$,
we must avoid making the label of $(x,z)$ smaller than that of
$(x,t)$. Transitivity would then put an extra rise at $x$.

Label each edge by itself. For $x\cov z$ and $y\cov w$ define
$(x,z)\le_L(y,w)$ by the following three disjoint cases:
\begin{equation}\label{eq:L}
\begin{array}{ll}
 x=y             & z\le_x w\text{ and } I(x,z)\subseteq I(x,w),\\
 x\cov y         & z\le_x y\text{ and } F(x,w)=y,\\
 x<y,\ x\not\cov y & \text{always}.
\end{array}
\end{equation}
Here $\le_x$ includes equality. In particular the first column
requires $x\le y$.

\begin{lemma}\label{lem:L}
The relation $\le_L$ is a partial order. Two consecutive edges
$(x,z),(z,w)$ rise, strictly or weakly, exactly when $F(x,w)=z$.
If \eqref{eq:F} holds and $F(x,y)=z$, then
\[
                 (x,z)<_L(x,t)
        \qquad(t\in\Aa(x,y)\setminus\{z\}).
\]
\end{lemma}

\begin{proof}
Reflexivity and antisymmetry follow at a common lower end.
For transitivity consider three edges with lower ends $x\le p\le y$.
Only $x=y$ and $x\cov y$ need checking. In the first case compose
the local orders and inclusions. In the second case, if $p=x$,
compose the two comparisons in $\le_x$. If $p=y$, write the
middle edge as $(y,q)$. The first comparison gives
$x\in I(y,q)$ and the second gives $I(y,q)\subseteq I(y,w)$.
Thus $F(x,w)=y$ as required. Applying the second row of
\eqref{eq:L} to consecutive edges gives the assertion about rises.

Finally, suppose $F(x,y)=z$ and take $p\in I(x,z)$. Condition
\eqref{eq:F} applied to $p\cov x<y$ gives $F(p,y)=x$.
Since $x<t\le y$, also $F(p,t)=x$. This proves
$I(x,z)\subseteq I(x,t)$, and $z<_x t$ gives strictness.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:criterion}]
Proceed by induction on the interval size. The assertion for
a singleton or a cover is immediate. Any rising chain from $x$
to $y$ must, after its first step to $z$, use the unique rising
suffix from $z$ to $y$. Its next vertex is $w=F(z,y)$ by induction.
By Lemma~\ref{lem:L} and \eqref{eq:F}, prepending $(x,z)$ gives
a rising chain exactly for $z=F(x,y)$. Hence there is exactly one.
The last assertion of the lemma puts it before every chain with
a different first edge. Induction takes care of chains sharing
that edge.
\end{proof}

\subsection{Recursive atom orders}\label{sec:rao}
In a recursive atom ordering (RAO) of $[x,\uh]$, order $\Aa(x)$
and recursively give $[z,\uh]$ an RAO for each $z\in\Aa(x)$.
Singletons require no choices. The following are the two
requirements of \cite[Definition~5.10]{BWI} in this notation.
\begin{enumerate}
\item All old covers come before all new ones in the order at
$z$, relative to the given step $x\cov z$.
\item If $x\cov z<y$ and some earlier atom at $x$ lies below
$y$, there is an old cover of $z$ below $y$.
\end{enumerate}
Here and below, lying below allows equality. Unless we specify
\emph{root independence}, the recursive choices at $z$ may
depend on how we reached it. These conditions restrict to a
smaller upper bound by deleting entries outside the interval.
Indeed a surviving old cover retains its witness below it, and
a witness for the second condition already lies below the given
$y$. By \cite[Theorem~5.11]{BWI}, admitting an RAO is equivalent
to CL-shellability.

\begin{corollary}\label{cor:orders}
For finite bounded posets, \eqref{eq:F} is equivalent to a
root-independent generalized recursive atom ordering (GRAO).
Conditions \eqref{eq:F} and \eqref{eq:P} together are equivalent
to a root-independent RAO. In particular
\[
 \text{totally ordered EL labels}\ \Longrightarrow\
 \text{root-independent RAO}\ \Longrightarrow\
 \text{EL labels in a poset}.
\]
\end{corollary}
\begin{proof}
For a fixed list at each element, \eqref{eq:F} says that if $z$
is not first up to $y$, the first cover of $z$ up to $y$ is old.
This gives the second RAO requirement. It also gives the
weakened first requirement in the GRAO definition
\cite[Definition~3.2]{HS}. Part (i)(b) tests only bounds $w$ with
$z\cov v\cov w$ for some $v$. If an old cover of $z$ lies
below $w$, the first cover below $w$ must be old. Here old
means above an earlier atom at $x$, possibly without covering
it. The reverse direction for a GRAO is precisely
\cite[Proposition~4.6]{HS} together with the automatic implication
in \eqref{eq:F}. To see why the two-step test extends to $y$,
take the earliest old cover below $y$ if one exists
\cite[Lemma~3.9]{HS}. If it is not first, condition (ii) above
$z$ gives an element covering it below $y$ with an earlier
competitor. By (i)(b) the first competitor there is old,
a contradiction. In an RAO the second requirement and priority
already imply the first-cover statement. Conversely \eqref{eq:P}
is exactly the first RAO requirement for the fixed lists.
Now apply Theorem~\ref{thm:criterion}.
\end{proof}

Hersh and Stadnyk transform a GRAO into an RAO, preserving first
atoms in rooted intervals \cite[Lemma~4.7 and Theorem~4.11]{HS}.
Their construction can use the incoming root to reorder other
atoms. Theorem~\ref{thm:labels} will show why the distinction
between preserving the first atoms and preserving root independence
matters even for existence.

For comparison, the first part of the definition of a recursive
first atom set of Lacina and Stadnyk \cite[Definition~5.1]{LS}
is the rooted form of \eqref{eq:F}. We read the root in
(ii)(c) as $r$ extended by $a_{i+1}$, the lower endpoint,
in place of the printed $a_i$, as in Figure~7 there and the
subscript note in the README of \cite{DM}. With our fixed lists the
backtracking requirement follows as well. If $z\ne F(x,y)$,
replace $z$ by $F(x,F(z,y))$. Each such step moves strictly
earlier at $x$ and stays below $y$, so the process reaches
$F(x,y)$. This is a descent at one vertex. In contrast, the cyclic
example in \cite[Refutations]{DM} changes internal vertices
of a saturated chain, using a recursive first atom set without
the local list hypothesis.

\subsection{Reordering simultaneously}\label{sec:incoming}

We now ask when a change of the lists can impose priority
without using the incoming root. All first atoms, including
those in intervals longer than two, must stay fixed.

\begin{proposition}\label{prop:nested}
Let the lists satisfy \eqref{eq:F}. Lists satisfying
\eqref{eq:F} and \eqref{eq:P} with the same first atoms exist
if and only if, for each $x$, the sets $I(x,z)$,
$z\in\Aa(x)$, form a chain under inclusion.
\end{proposition}
\begin{proof}
Preserving first atoms fixes the sets $I$. Suppose $z$ precedes
$t$ in an order satisfying priority. If some $p$ were in
$I(x,z)\setminus I(x,t)$, then relative to $p\cov x$ the cover
$t$ would be old and $z$ new. Thus $I(x,z)\subseteq I(x,t)$.

Conversely, sort the outgoing edges by increasing $|I(x,z)|$,
retaining their previous relative order in a tie. By the last
part of the proof of Lemma~\ref{lem:L}, every first atom
still precedes each of its competitors. Hence \eqref{eq:F}
and the sets $I$ are unchanged. If $w$ is old and $v$ new
relative to $p\cov x$, then $p\in I(x,v)\setminus I(x,w)$.
Nesting forces proper inclusion and puts $w$ first, as required.
\end{proof}

The proposition tests a specified system of first atoms.
A negative answer leaves open whether a different system works.
The proof in Section~\ref{sec:hand} will exclude all systems
for the Dyck example.

\subsection{An equivalent condition using topological ascents}
\label{sec:sc}

In an edge labeling, a pair of consecutive edges is a
\emph{topological ascent} if it is lexicographically first
among all saturated chains with the same endpoints, even when
their lengths differ. An EC-labeling requires a unique
saturated chain of topological ascents in each interval, and
distinct label sequences there with no one a prefix of another
\cite{Kozlov,HS}. In the nonpure case our comparison of
labeling rules uses a total order, or requires a chain that
strictly precedes every rival in each interval. See
Section~\ref{sec:arcs} for the distinction. We use self-consistency as in
\cite[Definition~5.1]{HS}. Each interval has a unique
lexicographically first saturated chain. If its first atom is
$a$ and $b$ is any competing atom, then for every upper
bound of both, with the lower endpoint unchanged, all chains
starting through $a$ lexicographically precede all those
starting through $b$.

\begin{corollary}\label{cor:sc}
For a finite bounded poset, existence of an EL-labeling,
existence of a self-consistent EC-labeling and existence
of an EC-labeling by pairwise distinct integers are equivalent.
\end{corollary}
\begin{proof}
Choose a distinct EL label for every edge by
Theorem~\ref{thm:criterion} and extend the label order linearly
to integers. The lexicographically first chains are unchanged.
In the original labeling a two-step chain is lexicographically
first exactly when it rises. Therefore the topological ascents
of the integer labeling are precisely the original rising
pairs. Distinct edge labels exclude equal sequences and
proper prefixes. They also give self-consistency, as in
\cite[Lemma~5.3]{HS}.

Conversely, start with a self-consistent EC-labeling. As in
the proof of \cite[Theorem~6.3]{HS}, at $x$ take a linear
extension of lexicographic order on the saturated chains
from $x$ to $\uh$. List successive distinct first atoms in
their order of appearance. Self-consistency ensures that the
lexicographically first chain to each $y>x$ starts with
$F(x,y)$. The edge labeling is independent of the root, so one
list per vertex suffices. Every segment of a lexicographically
first chain is itself first, by substitution and the prefix
condition. Consequently this chain is the unique chain of
topological ascents. Prepending $x\cov z$ to the first chain
from $z$ to $y$ gives that chain from $x$ exactly when the
first pair is a topological ascent. With $w=F(z,y)$ this
means $F(x,w)=z$, since $z\cov w$. This gives \eqref{eq:F}.
\end{proof}

For comparison with \cite[Proposition~12.13]{KBook}, label
each outgoing edge by its list position, separating different
vertices by an extra coordinate. Lexicographically first
chains are then greedy. Kozlov's SLEX condition says that
a first two-step segment and a first suffix starting after
one step force the whole chain to be first. For these lists
that is precisely the nonautomatic direction of \eqref{eq:F}.

The integers here realize EC. Extending the order may change
ordinary rises. Theorem~\ref{thm:ring} will make the distinction
necessary even if one can freely reassign labels.

\FloatBarrier
\section{When even the rises must depend on the root}\label{sec:angle}

What happens if we give up all the priority requirements,
including lexicographic precedence, and ask only for a
root-independent decision on each consecutive pair? A graph
gives a way to make these decisions incompatible. We first
describe the two versions of the construction.

\subsection{Angles and two extensions of a graph}
Fix a connected finite simple graph $G$ with $n$ vertices and
$m\ge 2$ edges. An \emph{angle} consists of two distinct edges
with a common endpoint, the \emph{joint}. Make a bounded poset
with three internal ranks. The objects at ranks $3,2,1$ are,
respectively, vertices, edges and specified subgraphs called
faces. An edge is covered by its two endpoints, and a face is
covered by exactly its own edges. Add the bounds $\ul,\uh$
and take transitive closure. We distinguish the following
choices.
\begin{enumerate}
\item In $P(G)$ use the vertices and edges of $G$. Take as
faces all angles and all simple cycles, each cycle once as
an edge set.
\item In $L(G)$ add two nonadjacent vertices $z,w$, each
joined to every original vertex by a spoke. Take as faces all
angles of \emph{the original graph} and the two triangles on
each original edge $uv$, with third vertex $z$ and $w$,
respectively.
\end{enumerate}
Both posets are graded of rank four. In an angle the edge
between its outer endpoints is never included, even if it
exists in $G$.

\begin{theorem}\label{thm:graph-family}
For both $P(G)$ and $L(G)$, every maximal chain of every
interval can be first in a recursive atom ordering of that
interval. For either poset the following are equivalent.
\begin{enumerate}
\item There is an $R$-labeling by some relation.
\item There is an EC-labeling.
\item There is an integer EL-labeling, with the same labels
working for strict and weak rises.
\item $m\le n$, that is, $G$ is a tree or has a unique cycle.
\end{enumerate}
Moreover, $L(G)$ is a lattice exactly when $G$ has no cycles
of lengths three or four.
\end{theorem}

\begin{proof}[Proof of the assertion about first chains]
We will use a simple check at the bottom. List the faces so
that each after the first has an old edge, one lying in an
earlier face. Require also that every vertex shared with the
preceding faces lie on an old edge of the face being added.
This checks the second RAO requirement for the common upper
bounds at ranks four and three. An upper bound at rank two
is itself an old edge. Within a face put the old edges first,
in a list whose nonempty prefixes are connected. This checks
the same requirement inside the face, since two edges below
a given vertex have that vertex as a common cover. At an edge
list old endpoints first, separately on each visit. The top
covers both endpoints.

In $P(G)$ start with any desired angle or cycle. Grow a
connected spanning subgraph, introducing each new vertex by
an angle consisting of a new edge to it and an old incident
edge. The resulting graph is a tree, or becomes one on deleting
an edge of the initial cycle. For each edge still absent add
its fundamental cycle in this tree. The old edges of such a
cycle are exactly a path. Finally list all unused faces, whose
edges are now all old. These orders meet the check and allow
the required connected prefixes inside every face.

In $L(G)$ list first all triangles at $z$, then all triangles
at $w$, in both cases following an edge order of $G$ with
connected nonempty prefixes. Finish with the angles. In
the first batch every previously used base vertex of the new
triangle has an old spoke, and after the first triangle at
least one such spoke contains the apex as well. In the second
batch the base edge is always old, and the same observation
applies to the second apex. Any triangle can start, by choosing
the first apex and first base edge. To start instead with an
angle, put it before the first batch and use its two edges
first in that batch. The two triangles have their base edges
old, the second also the spoke at the joint. We are then in
the same situation as after those two triangles alone. Omit
the initial angle from the final list.

Starting above the bottom, any edge of a face can start
a connected list, and either endpoint of an edge can start.
This proves the first-atom property in all upper intervals.
Restrict the order to the desired upper bound, as in
Section~\ref{sec:rao} and the proof of \cite[Lemma~4.1]{HS}.
At the first child there are no old covers. We can therefore
replace the ordering above this child by any RAO there.
Iterating gives the prescribed first chain.
\end{proof}

The order may depend on the chain prescribed. Even the first
two faces cannot be chosen arbitrarily. In $L(G)$ two
triangles on different base edges at different apices share
no edge, so listing them first and second fails at the top.

\subsection{The orientation forced by a triple assignment}
In a graded interval an EC-labeling picks the lexicographically
first two-step chain on every rank-two interval. The unique
chain of topological ascents condition makes these choices
a triple assignment. An ordinary EL-labeling also gives a
triple assignment, by its rises.

Suppose such an assignment exists. Direct each original edge
toward the vertex selected between it and $\uh$. At an angle
$uv,vt$ the two edges cannot both point away from $v$.
Indeed, between the angle and either outer vertex there is
only one intermediate edge. Both chains through the outer
vertices would therefore be preferred all the way to $\uh$.
Consequently the tail map injects the $m$ original edges into
the $n$ original vertices. This is the necessity part of
Theorem~\ref{thm:graph-family}. The graph-theoretic equivalence
between admitting an orientation of outdegree at most one
and being a pseudoforest is classical
\cite[Lemma~3.1]{BOO}. The role of the angles is to impose
that condition using just three-step intervals.

\subsection{A common integer labeling}

Suppose $m\le n$. In a tree choose a root of degree at least two
and orient toward it. In the other case orient the unique cycle
consistently and all remaining edges toward the cycle. At each
vertex of $G$ there is at most one outgoing edge.

We specify an order of faces, a local edge order on each face,
and an integer $B$ for each face. An edge is \emph{old} on a
face if an earlier face contains it. Within the local list put
$k=0,1,2$ on an edge according as zero, one or both of its
endpoints have occurred on preceding edges of this list.
The following properties will hold.
\begin{enumerate}
\item Each noninitial face has an old edge. Every vertex of
the face that lies in an earlier face lies on an old edge.
\item The local values $k$ are nondecreasing, with zero only
on the first edge. At $k=1$ the previously occurring endpoint
is the head.
\item The values $B\in\{-1,1,4,7\}$ are nondecreasing. On each
face the old edges are exactly those with $3k<B$.
\end{enumerate}

In $P(G)$ start with an angle at the root of the tree, or
with the cycle, taking $B=-1$. List the cycle edges in reverse
cyclic order, starting anywhere. The last edge has $k=2$,
since its tail as well as its head has appeared. Grow outward
by angles, taking an old edge first and an edge to a new vertex
second, with $B=1$. Finish with all remaining angles, with
$B=7$. At each such angle put the edge directed away from the
joint first if one exists. The second edge always points
toward the joint.

In $L(G)$ direct the spokes at $z$ toward $z$ and those at
$w$ away from $w$. Take a spanning tree in an order with
connected edge prefixes.
\begin{enumerate}
\item Take its triangles at $z$ in that order. Put both
spokes first, old before new when applicable. Use $B=-1$ on
the first triangle and $B=1$ thereafter.
\item Take its triangles at $w$ in the same order. Put the
base edge first, then the two spokes, again old before new.
Use $B=1$ on the first triangle and $B=4$ thereafter.
\item If one base edge remains, take its triangle at $z$,
spokes first and $B=4$, then the triangle at $w$, base first
and $B=7$.
\item Take the angles, with the order and $B=7$ as for the
remaining angles of $P(G)$.
\end{enumerate}
Indeed each noninitial tree edge in a batch has exactly one
endpoint in the preceding tree. In a triangle the second
local edge is a spoke directed toward the apex in the first
batch and toward a base vertex in the second. In either case
the head has appeared. The third edge has $k=2$.
These observations verify all three properties.

Take $N$ larger than the size of the poset. With positions
$i,j$ starting at one, use the following labels.
\[
\begin{array}{lc}
\text{cover step} & \text{label}\\ \hline
\ul\text{ to face }i & BN+i\\
\text{face to its edge }j &3kN+j\\
\text{edge to head, edge to tail}& 2N,\ 5N\\
\text{vertex to }\uh&4N
\end{array}
\]
Thus each row of outgoing labels increases strictly in the
specified order, with the head before the tail. Consecutive
labels are unequal. A two-step rise from the bottom selects
the first face containing the given edge. From a face to a
vertex it selects the first incident edge in the list. In
particular an edge with $k=2$ gives no rise to either endpoint.
From an edge to the top it selects the head.

From a face to the top the first edge alone rises through its
head. From the bottom to a vertex only the first face containing
it can work. In every later such face the first incident edge
is old, so it fails the first test. In the whole poset only
the first face can work, since each later face starts with an
old edge. In every case these choices give a rising chain, and
it is lexicographically first. Distinct outgoing labels separate
all chain words in a fixed interval. The two-step rises are
also exactly the topological ascents. This proves the remaining
labeling implications in Theorem~\ref{thm:graph-family}.

\subsection{The lattice and the flag numbers}
Assume $G$ has no triangles or four-cycles. All faces of
$L(G)$ are induced subgraphs on three vertices. Distinct
faces can share two vertices only along an edge. For two
angles this follows from uniqueness of a path of length at
most two between given distinct vertices. For an angle and a
triangle use the absence of triangles in $G$. The family of
vertex sets of faces, edges and vertices, with the empty and
full sets added, is therefore closed under intersection.
Reverse inclusion gives precisely $L(G)$, hence a lattice.
Conversely, in a triangle of $G$ take the angle formed by two
edges and a cone triangle on the third. The two outer vertices
are incomparable minimal common upper bounds. In a four-cycle
use the two length-two paths between opposite vertices. This
proves Theorem~\ref{thm:graph-family}.

Put $A=\sum_v\binom{\deg_G(v)}2$. For $S\subseteq\{1,2,3\}$
let $f_S$ count chains of proper elements with rank set $S$
and $h_S=\sum_{T\subseteq S}(-1)^{|S|-|T|}f_T$. Each angle
has two edges and three vertices, each cone triangle three of
each. Counting incidences gives
\begin{equation}\label{eq:theta}
\begin{array}{c|rr}
 S & f_S(L(G))&h_S(L(G))\\\hline
 \varnothing&1&1\\
 1&A+2m&A+2m-1\\
 2&m+2n&m+2n-1\\
 12&2A+6m&A+3m-2n+1\\
 3&n+2&n+1\\
 13&3A+6m&2A+4m-n-1\\
 23&2m+4n&m+n-1\\
 123&4A+12m&m-n+1
\end{array}
\end{equation}
All entries are positive when $m>n$. Take the graph of three
internally disjoint paths of lengths $2,3,3$ in
Figure~\ref{fig:angles}. Then $(n,m,A)=(7,8,11)$ and the
ranks of $L(G)$ have sizes $1,27,22,9,1$. The graph has
girth five. Theorem~\ref{thm:graph-family} and
\eqref{eq:theta} prove Theorem~\ref{thm:angle}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.52pt,
 dot/.style={circle,fill=white,draw,inner sep=1pt,minimum size=4.8mm,font=\small}]
\begin{scope}
\coordinate (a) at (-1.35,0);
\coordinate (b) at (1.35,0);
\coordinate (c) at (0,1.02);
\coordinate (d) at (0,-1.02);
\draw (a)--(b)--(c)--(a)--(d)--(b);
\foreach \v in {a,b,c,d} \node[dot] at (\v) {$\v$};
\end{scope}
\begin{scope}[shift={(6,0)}]
\coordinate (a) at (-2,0);
\coordinate (b) at (2,0);
\coordinate (c) at (0,0);
\coordinate (d) at (0.78,1.02);
\coordinate (e) at (-0.78,1.02);
\coordinate (f) at (-0.78,-1.02);
\coordinate (g) at (0.78,-1.02);
\draw (a)--(e)--(d)--(b)--(g)--(f)--(a)--(c)--(b);
\foreach \v in {a,b,c,d,e,f,g} \node[dot] at (\v) {$\v$};
\end{scope}
\end{tikzpicture}
\caption{Base graphs for $P(G)$ on $22$ elements (left) and
$L(G)$ on $60$ (right). The latter uses the paths $acb,aedb,afgb$.
The two apices are added only after the graph on the right
has been formed.}\label{fig:angles}
\end{figure}

For the left graph in Figure~\ref{fig:angles}, use $P(G)$.
The eight angles, two triangles and one four-cycle give
eleven faces. There are $22$ elements and no $R$-labeling.
An angle on a triangle has two incomparable minimal common
upper bounds with that triangle, namely its two edges.

The distinction between homotopy and homeomorphism matters
here. The two proper parts have flag $h$-vectors, in the order
of \eqref{eq:theta},
\[
 \begin{array}{c|rrrrrrrr}
 P(G)\ (22) &1&10&4&11&3&20&2&1\\
 L(G)\ (60) &1&26&21&22&8&46&14&2 .
 \end{array}
\]
For the first row there are $5$ edges, $4$ vertices and
$26$ face-edge incidences. Each incidence extends in two
ways. By pure shellability the proper-part complexes are
homotopy equivalent to one and two $2$-spheres, respectively,
with a wedge in the latter case \cite[\S3]{Wachs}. In both
complexes the edge from an angle to one of its outer
vertices belongs to only one triangle. Thus neither gives
the sphere realization of \cite[\S5(ii)]{ER}.

\begin{remark}\label{rem:short}
For \cite[\S5(i)]{ER} without shellability, take a rank-three
poset with proper part the disjoint union of two isolated
edges and the vertex-edge incidence graph of $K_4$. Put the
four vertices on the lower level and the six edges on the upper.
There is no four-cycle, so the bounded poset is a lattice.
The two levels have $6$ and $8$ elements and there are $14$
incidences, giving flag $h=(1,5,7,1)$. Each isolated edge
forces a rising maximal chain, a contradiction. This uses
the familiar hexagon obstruction
\cite[pp.~9--10]{KKW}, \cite[Example~2.5]{HSV} and adds a
component to obtain positivity. See also the disconnected
constructions in \cite{ER,Jojic}.
\end{remark}

\subsection{Why rank four is necessary}
In a CC-labeling, topological ascents are tested with the
root fixed. Each rooted interval has a unique chain of such
ascents \cite{Kozlov,LS}. A CL-shellable poset admits a
CC-labeling \cite[Theorem~6.4]{HS}. For instance, in an RAO
one can label each row of outgoing edges in its given order
by distinct integers, the old edges below the incoming label,
the new ones above. At the bottom start with any strictly
increasing row. A chain rises on a pair precisely when it
uses the first atom for that two-step segment. By the two
RAO conditions the greedy chain in each rooted interval is
the unique rising chain. Indeed, inducting from its suffix,
a nonfirst initial choice forces the greedy next step to
be old. Distinct labels within each row separate chain words
at the first difference.

\begin{proposition}\label{prop:rank}
A finite graded bounded CC-shellable poset of rank at most three
admits distinct integer labels realizing both strict and weak
EL, and also EC.
\end{proposition}
\begin{proof}
Only rank three needs an argument. The open interval is a bipartite graph.
Take a linear extension of the label order and a least chain
in each component. A losing pair could be replaced by the
winner in its two-step interval. The other interior vertex
is unchanged, so the chain stays in its component, and the
first strict comparison precedes any change of suffix.
Thus each component contains a chain of topological ascents.
Uniqueness gives connectivity.
Equivalently, the atoms can be ordered $a_1,\ldots,a_s$ so
that each after the first shares a coatom with some earlier
atom. The following is a refinement of the old and new coatom
construction in the rank-uniform setting of
\cite[Claim~6.2 and proof of Theorem~6.3]{Al}.
For each coatom $b$ let $F(b)$ be its earliest incident
atom. For $i>1$ choose $G(a_i)$ to be a coatom shared with
a predecessor. Choose $G(a_1)$ arbitrarily among its covers.

Use six successive blocks of integers. In increasing order
they label
\begin{enumerate}
\item the bottom edge to $a_1$,
\item the edges from each $a_i$ to $G(a_i)$,
\item all edges to the top,
\item all remaining $a_i\cov b$ with $a_i\ne F(b)$,
\item the remaining bottom edges, in the specified atom order,
\item all remaining $a_i\cov b$ with $a_i=F(b)$.
\end{enumerate}
Use distinct entries in each block. The rising middles on
two-step intervals are $F(b)$ from below and $G(a_i)$ from
above. Both are first in the corresponding rows. Only
$a_1$ and $G(a_1)$ choose each other, giving the unique
rising chain on the whole interval. This also checks EC.
For rank two put all bottom edges in order, the last edge
above the first atom higher than its incoming label, and
all other last edges lower. Ranks zero and one are immediate.
\end{proof}

Thus the graded CC versus EC question in \cite[\S7]{LS}
has minimum rank four. In fact, in either example every
CC-labeling has a two-step segment whose status as a
topological ascent changes with the root. Otherwise its
root-independent decisions would give a triple assignment.

For the CR versus ER question the same minimum follows directly.
In rank at most three the lower end of any two-step segment
has rank at most one and hence a unique root. The CR rise tests
therefore form a triple assignment. Giving the edges distinct
labels and taking the transitive closure as in
Section~\ref{sec:intro} gives ER, with the strict increases of
\cite[Definition~3.1]{GH}.

For this last separation alone one can already use the poset
$P_4$ of Ehrenborg and Readdy \cite[Theorem~4.1]{ER}, two
rank-four butterflies sharing only their bounds. They prove
that it has no $R$-labeling. Here is a CR-labeling. In each
copy index the two elements of each internal rank by $0,1$.
On a chain of indices $i,j,k$ prescribe rises successively
by $i=j$, $j=k$ and $k=f(i)$, taking $f(i)=0$ in the first
copy and $f(i)=1-i$ in the second. Start with label zero and
at each internal vertex add one for a rise and subtract one
otherwise. In each proper rooted interval the equations fix
the missing indices uniquely. On the whole interval we need
$i=j=k=f(i)$, giving just one solution. The added conditions
of CL-shellability and being a lattice in
Theorem~\ref{thm:angle} both fail for this earlier poset.
\FloatBarrier

\section{A cycle of forced comparisons}\label{sec:ring}
\newcommand{\ga}{\mathrel{\sim}}

We first prove Theorem~\ref{thm:ring}, giving a second,
hand-checkable negative answer to the integer-label question
\cite[Remark~12.12]{KBook}. This one retains a root-independent
RAO. For a rank-three
interval, join two of its atoms if they share a cover in the
interval. Every nonempty prefix of a recursive atom order
induces a connected graph. Indeed, each atom after the first
has a neighbor earlier in the order, by the second RAO
condition. In particular the center of a three-vertex path
cannot come last. This is the obstruction to placing two atoms
first used in \cite[proof of Theorem~3.1]{LS}. We use it in
four overlapping intervals at a time, to force specific
comparisons while retaining a root-independent RAO.

\subsection{The poset and its recursive orders}
Subscripts take values $0,1,2$ modulo three. In a row
indexed by $i$, write $j=i+1$ and $k=i-1$. Take the following
lists of covers, in the indicated order. The top has empty list.
\[
\begin{array}{@{}cl@{\quad}l@{}}
\text{Rank}&\text{Vertex}&\text{Covers}\\\hline
0&\ul&u,a_0,a_1,a_2\\
1&u&q_0,q_1,q_2,d_0,d_1,d_2,b_0,b_1,b_2\\
 &a_i&q_i,d_i,b_i,b_j\\
2&q_i&p_k,f_k,p_i,f_i,g_i,e_i,c_k\\
 &d_i&g_i,h_i\\
 &b_i&f_k,c_k,h_i,e_i,c_i\\
3&p_i,c_i&t,w_i\\
 &f_i&t,x_i\\
 &g_i&t,z_i,y_i\\
 &e_i&t,y_i,x_i,w_i\\
 &h_i&t,z_i\\
4&t,w_i,x_i,y_i,z_i&\uh
\end{array}
\]
Each entry on the right has the next rank. All vertices lie on
chains from $\ul$ to $\uh$. The level sizes are $1,4,9,18,13,1$.

For an incoming edge $x\cov v$ check that the old covers form
a prefix of the list at $v$. For $x=\ul$ every atom after $u$
has all its covers old. For $x=u$ the prefix lengths at
$q_i,d_i,b_i$ are $2i,1,5$, respectively, taking $i$ in
$\{0,1,2\}$. For $x=a_i$ the lengths in order are $0,1,4,2$.
For $x$ of rank two, the first atom has no old covers, and
at each later atom the old covers are $\{t\}$ or the entire
list. At higher ranks this condition is automatic.

For the second RAO condition only intervals of length at least
three need attention. From $\ul$, each later atom shares every
cover with $u$. From rank two use $t$. From rank one, for
upper endpoint $t$ or $\uh$, the nonzero prefix lengths just
computed suffice. The remaining atom graphs starting at $u$
are the unions of the cliques displayed below.
\[
\begin{array}{@{}ll@{\qquad}l@{}}
\text{Top}&\text{Cliques from }u&\text{Path from }a_i\\\hline
w_i&\{q_i,q_j\},\{q_i,b_i\},\{b_i,b_j,q_j\}&q_i\ga b_i\ga b_j\\
x_i&\{q_i,b_i\},\{q_i,b_j,q_j\}&b_i\ga q_i\ga b_j\\
y_i&\{d_i,q_i\},\{q_i,b_i\}&d_i\ga q_i\ga b_i\\
z_i&\{q_i,d_i\},\{d_i,b_i\}&q_i\ga d_i\ga b_i
\end{array}
\]
At $u$ every nonempty prefix of each restricted list is
connected. Intersecting with the atoms above $a_i$ gives the
paths in the last column, also with connected prefixes.
At $a_j$ and $a_k$ each nonempty restriction is a clique.
This proves the two conditions for the displayed lists.

\subsection{Why no total label order can work}
Now discard the lists and allow \emph{any} root-independent
RAO. At $a_i$, the paths for $w_i$ and $x_i$ rule out
$b_i$ and $q_i$, respectively, as the last among
$q_i,b_i,b_j$. The other two paths force $b_i$ last among
$q_i,d_i,b_i$. In particular $q_i$ precedes $b_i$, which
precedes $b_j$.

Suppose a totally ordered EL-labeling existed. Apply this
argument to the lists obtained by refining its edge labels,
using Theorem~\ref{thm:criterion} and Corollary~\ref{cor:orders}.
The middle elements in $[a_i,c_i]$, $[a_i,e_j]$ and
$[a_j,e_j]$ are respectively $\{b_i,b_j\}$, $\{b_j\}$ and
$\{q_j,b_j\}$. Thus
\begin{equation}\label{eq:cycle}
 \lambda(a_i,b_i)<\lambda(a_i,b_j)
       \le\lambda(b_j,e_j)\le\lambda(a_j,b_j).
\end{equation}
The first comparison is strict by \eqref{eq:strict}. The chain
through $b_j$ rises from $a_i$ to $e_j$. From $a_j$ to $e_j$
the chain through $b_j$ fails to rise since $q_j$ comes first.
This explains the reversed last comparison, valid for either
rise convention. Cycling $i$ through $0,1,2$ is impossible.
This proves Theorem~\ref{thm:ring}.

\section{Every atom can come first}\label{sec:flex}

We prove Theorem~\ref{thm:free}. The proof uses two finite
certificates. The first consists of explicit orders, with
references to smaller instances. The second is a refutation
using three-step intervals, independently of the first
certificate. Section~\ref{sec:check} gives the data and
reproduction details.

\subsection{Reconstructing the intervals}
For both examples one can generate the interval by taking all
subsets of the top positions, reading the retained letters,
filtering for the prefix and final conditions and containment
of the bottom, and identifying equal words. Test $x\sub y$
by matching each letter to the first available copy in $y$.
This works since moving a match earlier leaves all later
matches available. Store $U(x)=\{y:x\sub y\}$. The minimal
members of $U(x)\setminus\{x\}$ give $\Aa(x)$. This procedure
also verifies that every edge increases the number of $U$'s
and $H$'s combined by one. Table~\ref{tab:ranks} records the
sizes. A check using only a proposed cover list tests that it
is an antichain of strict upper bounds whose upper sets cover
all strict upper bounds.

\begin{table}[ht]
\centering
\caption{Numbers of distinct words at each relative rank.}
\label{tab:ranks}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
 & 0&1&2&3&4&5&6&7&8&9&Edges\\
\midrule
$\Qs$&1&2&6&22&84&219&265&132&24&1&5\,480\\
$\Qd$&1&10&42&128&192&50&1&&&&4\,687\\
\bottomrule
\end{tabular}
\end{table}

\subsection{A certificate of recursive orders}
For $x$ and $B\subseteq\Aa(x)$, ask for an RAO of $[x,\uh]$
whose first $|B|$ entries form $B$, with their order left
unspecified. To verify a state
$(x,B)$, scan its proposed permutation of $\Aa(x)$, checking that
$B$ occupies the initial $|B|$ places. Just before reading $z$,
let $V$ be the union of $U(t)$ over the atoms already read.
The two checks at $z$ are
\begin{align}
   B_z&=\Aa(z)\cap V,\qquad
       (z,B_z)\ \text{is a certified state},\label{eq:states}\\
   U(z)\cap V&=\bigcup_{w\in B_z} U(w).\label{eq:cone}
\end{align}
Start with $V=\varnothing$ and add $U(z)$ after this step.

\begin{lemma}\label{lem:states}
A state can be certified in this way if and only if it has
the required RAO.
\end{lemma}
\begin{proof}
The elements of $B_z$ are exactly the old covers. The inclusion
from right to left in \eqref{eq:cone} holds by transitivity.
The opposite inclusion asks for an old cover below each common
upper bound of $z$ and an earlier atom. This is the second RAO
condition. The recursive requirement \eqref{eq:states} gives
the first. Both directions follow by induction since the lower
endpoint strictly increases with each reference.
\end{proof}

The state with the empty list at $\uh$ starts the verification.
To find a certificate one tries unused atoms, first exhausting
$B$, discarding any choice failing \eqref{eq:cone} or the
recursive call. At a fixed state the set already used determines
the remaining initial requirement and $V$. Thus successful or
failed searches at the same used set can be reused. Such
memoization of recursive atom orders also occurs in
\cite{DPprior}. The use of the test here is to meet all
single-atom requests, including those outside any particular
RAO of the full interval.

For $\Qs$, start with $(\eps,\varnothing)$ and every
$(x,\{a\})$ with $x\cov a$. The certificate has $15\,899$
states and $215\,970$ references. The files in
\texttt{lean/} are \texttt{RAWords}, \texttt{RAStates},
the \texttt{RATable} series and \texttt{RAMap}. The reader
in \texttt{ra/audit.py} checks this certificate. It covers all $5\,480$
single-atom requests, of which $5\,456$ have at least two
choices of atom at $x$. By Lemma~\ref{lem:states} it proves
CL-shellability and the first-atom assertion. In particular,
all $29\,688$ unordered pairs of atoms in principal upper
intervals can occur in either order. Restricting from
$[x,\uh]$ shows that any atom of any interval can be first.
As in the proof of Theorem~\ref{thm:graph-family}, the first
child has no inherited old covers. Iterating gives the
assertion about each prescribed maximal chain.

The qualification about one atom is essential. In
$[\fl{H},\fl{UHDUHD}]$ take $\fl{HUD}$ and $\fl{UDH}$.
The former has covers $\fl{HUHD},\fl{UHDUD}$ in that interval,
the latter $\fl{UHDH},\fl{UDUHD}$. Their lists are disjoint.
If the two atoms came first and second, the second RAO condition
at $\fl{UHDUHD}$ would give a common cover, since the interval
is graded. This distinguishes the property tested here from
the freedom to prescribe any permutation in totally
semimodular posets \cite[Theorem~4.2.3]{Wachs}.

\subsection{An obstruction through rank six}\label{sec:noEL}
We prove that no lists at the vertices of $\Qs$ can satisfy
\eqref{eq:F}. Write $\pr(x,z,t)$ for the assertion $z<_x t$.
Use one Boolean variable for each requested unordered pair
$\{z,t\}$ at $x$, taking $\pr(x,t,z)$ to be the negation of
$\pr(x,z,t)$. For three distinct outgoing edges the clause
\begin{equation}\label{eq:triangle}
       \pr(x,a,b)\lor\pr(x,b,c)\lor\pr(x,c,a)
\end{equation}
excludes one orientation of a triangle. Every linear order
satisfies it.

Take $x\cov z\cov w\cov y$ and an atom $t$ of $[x,y]$
with $t\not\le w$. Condition~\eqref{eq:F} forces
\begin{equation}\label{eq:three}
 \pr(x,z,t)
 \ \lor\!
 \bigvee_{\substack{u\in\Aa(x,w)\\u\ne z}}\pr(x,u,z)
 \ \lor\!
 \bigvee_{\substack{v\in\Aa(z,y)\\v\ne w}}\pr(z,v,w).
\end{equation}
Indeed, if the two large disjunctions are false, then
$F(x,w)=z$ and $F(z,y)=w$. Thus $z$ must precede $t$ at $x$.
An empty disjunction is false.

For example the first record of the certificate is
\[
 (x,z,w,y,t)=(\fl{HUD},\fl{UHUDD},\fl{UUDHUDD},
                      \fl{UUDHUHDD},\fl{HUHD}).
\]
Besides $z$, the only atom up to $w$ is $\fl{UDHUD}$.
Besides $w$, the only atom at $z$ up to $y$ is $\fl{UHUHDD}$.
Thus at least one of the comparisons
\[
      \fl{UHUDD}<_x\fl{HUHD},\qquad
      \fl{UDHUD}<_x\fl{UHUDD},\qquad
      \fl{UHUHDD}<_z\fl{UUDHUDD}
\]
must hold. This accounts for the signed line $(-58,77,726)$
in the numerical certificate.

We used three-step intervals with $\rk(y)\le6$. Among the
clauses so obtained, it suffices to keep $336$ instances of
\eqref{eq:triangle} and $1\,763$ of \eqref{eq:three} on
$1\,097$ variables. The file \texttt{ne/witnesses.txt} gives
the words for each instance. A record with four entries gives
$(x,a,b,c)$ and one with five entries gives $(x,z,w,y,t)$.
The empty word is encoded by a dash. The $i$th row of
\texttt{ne/variables.txt}, starting at one, is the comparison
denoted by the positive literal $i$.

Here is the complete procedure for checking the refutation.
Form the set $C_i$ of signed literals in each of these $2\,099$
clauses, checking the covers and recomputing the two middle
sets in \eqref{eq:three}. The remaining rows, in
\texttt{ne/short.lrat}, have the form
\[
               i \quad C_i \quad 0 \quad
               j_1\ \cdots\ j_s \quad 0 .
\]
All references $j_k$ are positive and less than $i$.
\begin{enumerate}
\item Set $D=C_i$. The literals in $D$ are assumed false.
\item For $k<s$, check that $C_{j_k}\setminus D$ consists
of a single literal $b$. Adjoin $-b$ to $D$.
\item Check $C_{j_s}\subseteq D$. Retain $C_i$ and discard $D$.
\end{enumerate}
Every step in the second line forces $b$ to be true. The
third line is a contradiction, so $C_i$ follows from earlier
clauses. There are $2\,013$ such rows with $50\,557$ references.
The last row, number $4\,112$, gives the empty clause.
The two word tests and this derivation are checked in the
accompanying proof, where the propagation steps are expanded
to binary resolution. This proves the obstruction without
any assumption on orders outside the recorded comparisons.
Theorem~\ref{thm:criterion} now excludes EL-labelings of $\Qs$.
We still have to consider the opposite order.

\subsection{Regenerating both tests from the endpoints}
\label{sec:bool}
One need not find the particular clauses of our certificate
to repeat the search. For each unordered pair of atoms use one
comparison variable as above, and forbid both orientations of
each triangle. This gives one linear order per vertex. For
$x<y$, choose at least one literal $q(x,y,z)$ with
$z\in\Aa(x,y)$, requiring it to imply that $z$ precedes every
other member of this set. Thus exactly one is true.
For $x\cov z\cov w\le y$ impose
\[
        q(z,y,w)\ \land\ q(x,w,z)\quad\Longrightarrow\quad q(x,y,z).
\]
These clauses are equivalent to \eqref{eq:F}, since the other
implication follows from taking minima. For $\Qs$ generate
intervals whose upper rank is at most six and whose length
is at most three, including all their subintervals. This
already gives an unsatisfiable system. For $\Qd$ take all
intervals. A satisfying assignment gives the lists needed in
Section~\ref{sec:hand}. Once the order relation and covers are
available, filling the first-atom table and testing \eqref{eq:F}
for given lists takes $O(n|E|+n^2)$ time for $n$ vertices
and edge set $E$. Indeed one may scan all edges for each
upper endpoint. No enumeration of saturated chains is needed.

\subsection{Reading the same interval downwards}\label{sec:dual}

Apply the test of Theorem~\ref{thm:criterion} to
$\Qs^{\mathrm{op}}$. Its lists are permutations of the lower
covers of each word. They are given in
\texttt{review/ec-full/dual-order.json} in the supplement.
For example, the
lists at $\fl{UHHDH}$ and $\fl{UHDH}$ are respectively
\[
   (\fl{UHHD},\fl{UHDH},\fl{HHH}),\qquad
   (\fl{UHD},\fl{UDH},\fl{HH}).
\]
Use $F$ in the opposite order throughout this paragraph.
For each $x$ scan its list once for each endpoint $y$ strictly
below $x$ in the original order. Record the first entry
containing $y$. This gives $37\,931$ entries $F(x,y)$.
For every eligible $z$ other than $y$, put $w=F(z,y)$.
There are $32\,451$ cases with $F(x,w)=z$. In each,
$F(x,y)=z$. The other implication of \eqref{eq:F} holds
by construction, proving the EL assertion.

For a second check, label each downward edge by itself. Require
a first edge to precede all other possible first edges in its
interval. Also require the two edges on the chosen path of
each two-step interval to increase. Take transitive closure.
The resulting $73\,431$ strict comparisons give precisely
$11\,975$ rises among the $32\,076$ consecutive pairs.
Requiring the \emph{entire} row orders could give extra rises.
In the displayed example, the edge from $\fl{UHHDH}$ to
$\fl{UHDH}$ precedes the edge from there to $\fl{UDH}$.
Placing this last edge before the one to $\fl{HH}$ would
make the path through $\fl{UHDH}$ rise even though the first
choice to $\fl{HH}$ is $\fl{UHHD}$.

Reverse each edge and the order on the labels
\cite[after Example~2.2]{ERB}. Reversal of chains preserves
the rise condition in this way, giving the $R$-labeling of
$\Qs$. Lexicographic precedence need not survive. This
completes the proof of Theorem~\ref{thm:free}.

\section{A label poset that cannot be replaced by a chain}\label{sec:hand}

We turn to the Dyck interval $\Qd$ of Theorem~\ref{thm:labels}.
Here the separation is between \eqref{eq:F} and \eqref{eq:P}
themselves. The proof of failure of \eqref{eq:P} will use no
transitivity between comparisons at a vertex.

\subsection{Orders satisfying the first-atom identity}
The file \texttt{pure/orders.json} gives one ordered list for
each of the $424$ words, with the empty list at the top.
The following is a direct test using $U$ and $\Aa$ as in the
preceding section.
\begin{enumerate}
\item Check that the list at $x$ is a permutation of $\Aa(x)$.
For each $y\in U(x)\setminus\{x\}$ store the first entry $z$
with $y\in U(z)$ as $F(x,y)$.
\item For every $x\cov z$ and $y\in U(z)\setminus\{z\}$,
take $w=F(z,y)$ and check that $F(x,w)=z$ and $F(x,y)=z$
have the same truth value.
\end{enumerate}
The two loops record $18\,528$ first atoms and pass $98\,486$
tests. To check several $y$'s at a time, hold $x\cov z$ fixed.
Let $V$ be the union of the upper sets of the earlier atoms
at $x$. For $w$ in the list at $z$ let $V'$ be the analogous
union before $w$. For each of the $40\,316$ two-step chains
one only needs
\[
                w\notin V\quad\Longrightarrow\quad
                    V\cap U(w)\subseteq V'.
\]
Indeed, $w\notin V$ means $F(x,w)=z$, and $U(w)\setminus V'$
is precisely the set of $y$ with $F(z,y)=w$. This is the
set test used in the formal proof. Theorem~\ref{thm:criterion}
now provides the required EL-labeling.

One can see the need for incomparability in this labeling.
Consider
\[
 \begin{array}{lll}
 x=\fl{UUDUDDUD},& y=\fl{UUUDDDUD},&z=\fl{UUUDUDDUDD},\\
 w=\fl{UUUUDUDDUDDD},& v=\fl{UUUDUUDDUDDD}.&
 \end{array}
\]
The four lists of available middle words in the supplied orders are
\[
\begin{array}{c|cc}
       & w & v\\\hline
 x & (z) & (\fl{UUDUUDDUDD},z)\\
 y & (\fl{UUUUDDDUDD},z) & (z).
\end{array}
\]
Consequently $x\in I(z,w)\setminus I(z,v)$ and
$y\in I(z,v)\setminus I(z,w)$. A comparison in either direction
between $(z,w)$ and $(z,v)$ would introduce an extra rise.
This calculation concerns the displayed choice of lists. To rule
out all choices we next use a different part of the interval.

\subsection{A short obstruction to priority}
In the remainder of the proof a row $(x,z,w,v,t)$ means that
$z,t$ are distinct covers of $x$, $w$ covers both, $v$ covers
$z$, and $t\not\le v$. Put $S=\Aa(x,v)\setminus\{z\}$.
Each row forces the clause
\begin{equation}\label{eq:old}
         \pr(x,z,t)\lor\pr(z,w,v)
                  \lor\bigvee_{s\in S}\pr(x,s,z).
\end{equation}
If the first and last terms fail, then $t<_x z$, making $w$
old, and $F(x,v)=z$, making $v$ new. Hence \eqref{eq:P} gives
the middle term.

Tables~\ref{tab:names} and~\ref{tab:rows} give fourteen names
for comparisons and $29$ rows. To check $S$, delete one $U$
and one $D$ from $v$, keeping distinct legal words containing
$x$ and omitting $z$. The only nonempty sets are singletons,
as follows.
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c|cccc}
  \text{Row}&15&18&21&27\\\hline
  s&\fl{UUUDDDUUDUDD}&\fl{UUUDUDDUDUDD}&
    \fl{UUUDUDDDUUDD}&\fl{UUUDDUUDDUDD}
\end{array}
\]
Reverse each word and interchange $U$ and $D$. This reflection
fixes both endpoints and preserves containment. Applying it to
all entries of a comparison gives a new comparison, denoted by
a star. Use the $29$ reflected rows as well. No symmetry of a
putative system of orders is assumed. Directly from the names,
\[
          g^*=g,\qquad h^*=\neg h,\qquad n^*=\neg n .
\]
The $58$ clauses comprise $50$ binary and eight ternary clauses
on $53$ comparisons up to complementation.

\begin{table}[p]
\centering
\small
\setlength{\tabcolsep}{.7em}
\renewcommand{\arraystretch}{.96}
\caption{Names of comparisons. Each row denotes $\pr(x,z,t)$.}
\label{tab:names}
\begin{tabular}{@{}clll@{}}
\toprule
 & $x$ & $z$ & $t$\\
\midrule
$a$ & \texttt{UUUD\,UDDU\,DUDD} & \texttt{UUUD\,DUDD\,UDUU\,DD} & \texttt{UUUD\,UUDD\,UDUD\,DD}\\
$b$ & \texttt{UUUD\,DDUD\,UD} & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUD\,UDDU\,DUDD}\\
$c$ & \texttt{UUUD\,DUUD\,DD} & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUD\,UDUD\,UDDD}\\
$d$ & \texttt{UUDU\,UDUD\,UDDD} & \texttt{UUDD\,UUDU\,UDUD\,DD} & \texttt{UUUD\,UUDD\,UDUD\,DD}\\
$e$ & \texttt{UDUU\,UDUD\,DD} & \texttt{UUDU\,DUUD\,UDDD} & \texttt{UUDU\,UDUD\,UDDD}\\
$f$ & \texttt{UUDD\,UUDU\,DD} & \texttt{UUDU\,DDUU\,DUDD} & \texttt{UUDU\,DUUD\,UDDD}\\
$g$ & \texttt{UUUD\,UDUD\,UDDD} & \texttt{UUUD\,DUDU\,DUUD\,DD} & \texttt{UUUD\,UUDU\,DDUD\,DD}\\
$h$ & \texttt{UUDU\,DDUU\,DUDD} & \texttt{UUDU\,DDUU\,UDUD\,DD} & \texttt{UUUD\,UDDD\,UUDU\,DD}\\
$i$ & \texttt{UUDU\,DUDU\,DD} & \texttt{UUDU\,DDUU\,DUDD} & \texttt{UUUD\,UDDU\,DUDD}\\
$j$ & \texttt{UUUD\,UDDD\,UD} & \texttt{UUUD\,UDDD\,UUDD} & \texttt{UUUD\,UDDU\,DUDD}\\
$k$ & \texttt{UUDD\,UUDU\,DD} & \texttt{UUDU\,DUUD\,UDDD} & \texttt{UUUD\,DUDU\,DUDD}\\
$l$ & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUD\,DUDU\,UDUD\,DD} & \texttt{UUUU\,DDUD\,UDDU\,DD}\\
$m$ & \texttt{UUDD\,UUDU\,DD} & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUD\,DUUD\,DUDD}\\
$n$ & \texttt{UUUD\,UDUD\,UDDD} & \texttt{UUUD\,DUDU\,UDUD\,DD} & \texttt{UUUD\,UDDU\,DUUD\,DD}\\
\bottomrule
\end{tabular}
\par\vspace{.9em}
\footnotesize
\setlength{\tabcolsep}{.26em}
\renewcommand{\arraystretch}{1.03}
\caption{Witnesses for priority. Use each row and its reflection in \eqref{eq:old}.}
\label{tab:rows}
\begin{tabular}{@{}rlllll@{}}
\toprule
 & $x$ & $z$ & $w$ & $v$ & $t$\\
\midrule
1 & \texttt{UUUU\,DDUD\,DD} & \texttt{UUUD\,UDDU\,DUDD} & \texttt{UUUD\,UUDD\,UDUD\,DD} & \texttt{UUUD\,DUDD\,UDUU\,DD} & \texttt{UUUD\,UDUD\,UDDD}\\
2 & \texttt{UUUU\,DDUD\,DD} & \texttt{UUUD\,UDUD\,UDDD} & \texttt{UUUD\,UDDU\,DUUD\,DD} & \texttt{UUUD\,DUDU\,UDUD\,DD} & \texttt{UUUD\,UDDU\,DUDD}\\
3 & \texttt{UUUD\,DUUD\,DD} & \texttt{UUUD\,UDUD\,UDDD} & \texttt{UUUD\,DUDU\,DUUD\,DD} & \texttt{UUUD\,UUDU\,DDUD\,DD} & \texttt{UUUD\,DUDU\,DUDD}\\
4 & \texttt{UUUD\,DUUD\,DD} & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUD\,DUUD\,UDUD\,DD} & \texttt{UUUD\,DUDD\,UDUU\,DD} & \texttt{UUUD\,UDUD\,UDDD}\\
5 & \texttt{UUUD\,DDUD\,UD} & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUD\,DUDD\,UDUU\,DD} & \texttt{UUUD\,DUUD\,UDUD\,DD} & \texttt{UUUD\,UDDU\,DUDD}\\
6 & \texttt{UUUD\,DDUD\,UD} & \texttt{UUUD\,UDDU\,DUDD} & \texttt{UUUD\,DUDD\,UDUU\,DD} & \texttt{UUUD\,UUDD\,UDUD\,DD} & \texttt{UUUD\,DUDU\,DUDD}\\
7 & \texttt{UUUU\,DDUD\,DD} & \texttt{UUDU\,UDUD\,UDDD} & \texttt{UUUD\,UUDD\,UDUD\,DD} & \texttt{UUDD\,UUDU\,UDUD\,DD} & \texttt{UUUD\,UDUD\,UDDD}\\
8 & \texttt{UUUU\,DDUD\,DD} & \texttt{UUUD\,UDUD\,UDDD} & \texttt{UUUD\,UUDU\,DDUD\,DD} & \texttt{UUUD\,DUDU\,UDUD\,DD} & \texttt{UUDU\,UDUD\,UDDD}\\
9 & \texttt{UUUD\,DUUD\,DD} & \texttt{UUUD\,UDUD\,UDDD} & \texttt{UUUD\,DUDU\,UDUD\,DD} & \texttt{UUUD\,UUDU\,DDUD\,DD} & \texttt{UUUD\,DUDU\,DUDD}\\
10 & \texttt{UUUU\,DDUD\,DD} & \texttt{UUUD\,UDDU\,DUDD} & \texttt{UUUD\,UUDD\,UDUD\,DD} & \texttt{UUUD\,DUDD\,UDUU\,DD} & \texttt{UUDU\,UDUD\,UDDD}\\
11 & \texttt{UUUU\,DDUD\,DD} & \texttt{UUDU\,UDUD\,UDDD} & \texttt{UUUD\,UUDD\,UDUD\,DD} & \texttt{UUDD\,UUDU\,UDUD\,DD} & \texttt{UUUD\,UDDU\,DUDD}\\
12 & \texttt{UUDD\,UUDU\,DD} & \texttt{UUDU\,DUUD\,UDDD} & \texttt{UUUD\,UDDU\,UDUD\,DD} & \texttt{UUDU\,UDUU\,DUDD\,DD} & \texttt{UUDU\,DDUU\,DUDD}\\
13 & \texttt{UDUU\,UDUD\,DD} & \texttt{UUDU\,DUUD\,UDDD} & \texttt{UUDU\,UDUU\,DUDD\,DD} & \texttt{UUUD\,UDDU\,UDUD\,DD} & \texttt{UUDU\,UDUD\,UDDD}\\
14 & \texttt{UDUU\,UDUD\,DD} & \texttt{UUDU\,UDUD\,UDDD} & \texttt{UUDD\,UUDU\,UDUD\,DD} & \texttt{UUUD\,UUDD\,UDUD\,DD} & \texttt{UUDU\,DUUD\,UDDD}\\
15 & \texttt{UUDD\,UUDU\,DD} & \texttt{UUDU\,DDUU\,DUDD} & \texttt{UUDU\,DDUU\,UDUD\,DD} & \texttt{UUUD\,UDDD\,UUDU\,DD} & \texttt{UUDU\,DUUD\,UDDD}\\
16 & \texttt{UDUU\,DUDD} & \texttt{UUDD\,UUDU\,DD} & \texttt{UUDU\,DDUU\,DUDD} & \texttt{UUUD\,DDUU\,DUDD} & \texttt{UUDU\,DUDU\,DD}\\
17 & \texttt{UDUU\,DUDD} & \texttt{UUDU\,DUDU\,DD} & \texttt{UUDU\,DDUU\,DUDD} & \texttt{UUUD\,UDDU\,DUDD} & \texttt{UUDD\,UUDU\,DD}\\
18 & \texttt{UUDU\,DUDU\,DD} & \texttt{UUDU\,DDUU\,DUDD} & \texttt{UUDU\,DDUU\,UDUD\,DD} & \texttt{UUUD\,UDDD\,UUDU\,DD} & \texttt{UUDU\,DUUD\,UDDD}\\
19 & \texttt{UUDU\,DUDU\,DD} & \texttt{UUUD\,UDDU\,DUDD} & \texttt{UUUD\,UDDU\,UDUD\,DD} & \texttt{UUUU\,DUDD\,DUDU\,DD} & \texttt{UUDU\,DDUU\,DUDD}\\
20 & \texttt{UUUD\,UDDD\,UD} & \texttt{UUUD\,UDDU\,DUDD} & \texttt{UUUU\,DUDD\,DUDU\,DD} & \texttt{UUUD\,UDDU\,UDUD\,DD} & \texttt{UUUD\,UDDD\,UUDD}\\
21 & \texttt{UUUD\,UDDD\,UD} & \texttt{UUUD\,UDDU\,DUDD} & \texttt{UUUU\,DUDD\,UDDU\,DD} & \texttt{UUUD\,UDDU\,DUUD\,DD} & \texttt{UUUD\,UDUD\,DUDD}\\
22 & \texttt{UUDU\,DDUU\,DD} & \texttt{UUUD\,UDDU\,DUDD} & \texttt{UUUD\,UDDU\,DUUD\,DD} & \texttt{UUUU\,DUDD\,UDDU\,DD} & \texttt{UUDU\,DUDU\,UDDD}\\
23 & \texttt{UUUU\,DUDD\,DD} & \texttt{UUUD\,UDUD\,UDDD} & \texttt{UUUD\,UUDU\,DDUD\,DD} & \texttt{UUUD\,DUDU\,DUUD\,DD} & \texttt{UUUD\,UDUD\,DUDD}\\
24 & \texttt{UUUU\,DUDD\,DD} & \texttt{UUUD\,UDUD\,DUDD} & \texttt{UUUD\,UUDU\,DDUD\,DD} & \texttt{UUUD\,DUDU\,DDUU\,DD} & \texttt{UUUD\,UDUD\,UDDD}\\
25 & \texttt{UUUD\,DUDD\,UD} & \texttt{UUUD\,UDUD\,DUDD} & \texttt{UUUD\,DUDU\,DDUU\,DD} & \texttt{UUUD\,UUDU\,DDUD\,DD} & \texttt{UUUD\,DUDU\,DUDD}\\
26 & \texttt{UUUD\,DUDD\,UD} & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUU\,DDUD\,UDDU\,DD} & \texttt{UUUD\,DUDU\,UDUD\,DD} & \texttt{UUUD\,UDUD\,DUDD}\\
27 & \texttt{UUDD\,UUDU\,DD} & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUD\,DUDU\,UDUD\,DD} & \texttt{UUUU\,DDUD\,UDDU\,DD} & \texttt{UUDU\,DUUD\,UDDD}\\
28 & \texttt{UUDD\,UUDU\,DD} & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUD\,DUUD\,UDUD\,DD} & \texttt{UUUU\,DDUD\,DUDU\,DD} & \texttt{UUUD\,DUUD\,DUDD}\\
29 & \texttt{UUUD\,DDUD\,UD} & \texttt{UUUD\,DUDU\,DUDD} & \texttt{UUUU\,DDUD\,DUDU\,DD} & \texttt{UUUD\,DUUD\,UDUD\,DD} & \texttt{UUUD\,UDDU\,DUDD}\\
\bottomrule
\end{tabular}
\end{table}

For completeness the following is a hand derivation. In each
group substitute along the rows from top to bottom. Use unit
propagation, retaining all the hypotheses in the group and
every consequence already obtained from its rows. Here and in the proof
$\bar a$ means $\neg a$.
\[
\begin{array}{rcl@{\qquad\qquad}rcl}
\text{Rows}&\text{Assume}&\text{Obtain}&
\text{Rows}&\text{Assume}&\text{Obtain}\\\hline
1\text{--}2&a&\bar n&
18&\bar h,i&i^*\\
3\text{--}6&\bar g&\bar c,\ b,\ a&
19\text{--}20&i&\bar j\\
7\text{--}9&d&\bar c&
21\text{--}22&\bar e^*,\bar j&k^*\\
10\text{--}11&a&\bar d&
23\text{--}26&g&\bar l\\
12\text{--}14&f&e,\ d&
27&k,\bar l&\bar m\\
15\text{--}17&\bar f,\bar h&i&
28\text{--}29&\bar m&b
\end{array}
\]
For example, row 15 starts with the literals $f,h$. If
neither of them holds, its only remaining literal gives
\[
 \pr(\fl{UUDDUUDUDD},\fl{UUUDDDUUDUDD},\fl{UUDUDDUUDUDD}).
\]
This negates the second literal of row 16. Its first literal
negates the first one in row 17, giving $i$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:labels}]
If $a$ and $a^*$ both hold, rows 1--2 and their reflections
give $\bar n$ and $\bar n^*$, impossible. If $g$ is false,
rows 3--6 and their reflections force $a$ and $a^*$, since
$g^*=g$. Hence $g$ is true.

If $d$ holds, rows 7--9 give $\bar c$, rows 4--6 give $b$
and $a$, and rows 10--11 give $\bar d$. Thus $d$ is false.
Row 14 excludes $e$, and the implication from $f$ to $e$
in rows 12--13 excludes $f$. The reflected argument also rules out $d^*,e^*,f^*$.

Exactly one of $h,h^*$ is false. In either case, rows 15--18
or their reflections give both $i$ and $i^*$. Now use both
sets of rows. Rows 19--22 give $j,j^*$ false and $k,k^*$
true. From $g$ and rows 23--26 we get $l,l^*$ false. Thus
rows 27--29 give $m,m^*$ false and $b,b^*$ true. Row 6 and
its reflection force $a$ and $a^*$, the contradiction already
obtained. This excludes \eqref{eq:P} and proves both negative
assertions by Theorem~\ref{thm:criterion} and
Corollary~\ref{cor:orders}.
\end{proof}

\section{Which two-step choices can be realized?}\label{sec:graphs}

We now fix less data than a list at every vertex. The input
will prescribe only the winning chains on two-step intervals.
Different questions about realizing these choices lead to
different directed graphs.

We start with a finite bounded graded poset $P$. On finite
posets without bounds we only require a rank function increasing
by one on covers and impose all chain conditions, including
uniqueness and distinct label words, in each closed interval.
Choose a middle element
$m(x,w)$ for each interval of rank two. Call a chain
\emph{preferred} if every consecutive pair of edges uses the
chosen middle element. Require exactly one preferred saturated
chain in every interval. This is the triple assignment of
Ehrenborg and Readdy \cite[Definition~2.3 and Proposition~2.4]{ER},
equivalent to an $R$-labeling with an arbitrary relation.
It supplies no lexicographic test. An EL-labeling realizes these choices
if the preferred pairs are precisely the rises. For an
EC-labeling the corresponding condition uses \emph{topological}
ascents, meaning pairs strictly lexicographically first on their
two-step intervals. An EC-labeling requires a unique chain
of topological ascents in each interval and distinct,
prefix-free label sequences there
\cite{Kozlov,HS,LS}. Prefix-freeness for distinct sequences
is automatic here.

Here is a small test for the direction of a table. Write
\[
 a=\fl H,\quad b=\fl{UD},\quad p=\fl{HUD},\quad q=\fl{UDH},
 \quad s=\fl{HUDH},\quad t=\fl{UDHUD}.
\]
Read the lists of Section~\ref{sec:dual} upwards, keeping the
same middle elements. We get $m(\eps,p)=a$, $m(\eps,q)=b$
and, for $x=a,b$, $m(x,s)=p$, $m(x,t)=q$.
Write $L_{uv}$ for a putative EC label. The first two choices
force $L_{\eps a}=L_{\eps b}$ and then
$L_{ap}<L_{bp}$ and $L_{bq}<L_{aq}$. The other four force
$L_{xp}=L_{xq}$ for both $x$, a contradiction. Thus even EC
cannot retain this table. This does not decide whether
$\Qs$ admits an EC-labeling with different choices.

Form a directed graph $R$ on the cover edges. For every
$x\cov z\cov w$ with $z\ne a=m(x,w)$, put in the comparison
\[
                        (x,a)\longrightarrow (x,z).
\]
Every arc stays at a common lower end. Form a graph $T$ by
adding to $R$ the comparisons
\begin{equation}\label{eq:vert}
        (x,a)\longrightarrow (a,w),\qquad
        (z,w)\longrightarrow (x,z).
\end{equation}
Include the first comparison even in an interval with a unique
middle element. Finally, form $C$ by contracting the strongly
connected components of $R$, retaining arcs between different
components. Whenever $(x,a)$ and $(x,z)$ above lie in the
same component, add an arc in $C$ from the component of
$(a,w)$ to that of $(z,w)$.

\begin{proposition}\label{prop:graphs}
Under the unique preferred chain hypothesis, the choices
are realizable by an EL-labeling exactly when $R$ is acyclic,
by a totally ordered EL-labeling exactly when $T$ is acyclic,
and by an EC-labeling exactly when $C$ is acyclic.
The EC labels in the last test may be taken to be integers.
For bounded $P$, a root-independent RAO realizes the choices as first atoms
exactly when $R$ is acyclic and at each $x$ the sets
$I_m(x,z)=\{p:p\cov x,\ m(p,z)=x\}$ are nested.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:strict} forces each comparison of $R$ strictly.
Conversely, a topological ordering of $R$ gives lists $<_x$.
Repeatedly taking the first available cover toward $y$ gives a
preferred chain, since each step is also first up to the vertex
two steps ahead. By uniqueness it is the preferred chain. Now
$x\cov z$ followed by the preferred chain to $y$ is preferred
exactly when its first pair is. This is \eqref{eq:F}, so
\eqref{eq:L} realizes the choices. Here $I=I_m$. For a
root-independent RAO, necessity follows from the first-atom
test and priority. Sufficiency follows by applying
Proposition~\ref{prop:nested} to these lists.

With total labels the arcs of $T$ give weak inequalities.
Any cycle using a vertical comparison must go both up and down
in rank. At least one inequality is then strict under either
convention on rises. A cycle wholly in $R$ is also impossible.
Conversely, use distinct integers in topological order in $T$.
The rises are exactly the desired pairs. For lexicographic
precedence, replace any nonpreferred pair by the preferred
one. Its first edge has strictly smaller label. Finiteness
gives termination at the unique preferred chain.

For EC the arcs of $R$ give only weak inequalities. Every
strongly connected component has a single label. On a tie,
the comparison between second edges must be strict. A cycle
in $C$ would have to use such a strict comparison. Conversely,
assign distinct integers in topological order to the components
of $C$. Every preferred pair is strictly lexicographically first,
either on the first edge or on the second. Distinct chains of
an interval have distinct label sequences. At the last vertex
where they differ, the outgoing edges have different lower
ends and hence different components. Finally replacing
nonpreferred pairs strictly decreases the label sequence,
so the preferred chain is lexicographically first as well.
\end{proof}

The proposition is a test for \emph{specified} choices.
In particular, excluding EL from available choices does not
by itself exclude EC. The distinction is relevant to the
graded question on CC- and EC-shellability in \cite[\S7]{LS}.

\subsection{Testing uniqueness}
The hypothesis on preferred chains can itself be checked in
cubic time in $n=|P|$, given the middle elements. For $x\cov z\le y$
count preferred chains from $x$ to $y$ starting with $z$.
With all sums capped at two the recurrence is
\[
 p(x,z,z)=1,\qquad
 p(x,z,y)=
 \sum_{\substack{z\cov w\le y\\m(x,w)=z}}p(z,w,y)
       \quad(z<y).
\]
For each $x<y$ the sum over first steps must be one.
Fix $y$ and process $x$ in decreasing rank. Each pair $(x,w)$
two ranks apart with $w\le y$ contributes to just one sum,
using $z=m(x,w)$, so $O(n^2)$ additions suffice for each $y$.
The graphs can be built by scanning triples. To check nesting,
order the sets at each vertex by size and test consecutive
inclusions. With an explicit order matrix, or after transitive
closure, the tests of Proposition~\ref{prop:graphs} therefore
take $O(n^3)$ time in the usual unit-cost model. This bound
does not include searching for the choices.

\subsection{Using a fixed linear extension}\label{sec:mixed}
There is a further interpretation of the graph $C$. Suppose
we test rises in a label poset but compare words by a fixed
linear extension of that poset. We call this the \emph{mixed
convention}. We still require a unique rising chain in every
interval, strictly first for the comparison of words.

\begin{theorem}\label{thm:mixed}
On a finite graded poset the mixed convention is equivalent,
for existence, to EC. One may prescribe the same two-step
choices in both assertions. An equivalent existence statement
allows one to choose both a binary relation for the rises
and a total order on the same labels for lexicographic
comparison. No compatibility is imposed.
\end{theorem}
\begin{proof}
In the last formulation the unique rising chain of each
two-step interval must still have strictly first word. Thus
the arcs of $R$ give weak comparisons, and ties in the first
position force strict comparisons in the second. As in
Proposition~\ref{prop:graphs}, $C$ is acyclic. All these
arguments are internal to intervals and need no global bounds.

Conversely, label the components as in the EC construction,
using successively larger integers for successively larger
ranks of the lower end. This is possible since arcs of $C$
compare only edges of the same rank. We claim that
$I_m(x,a)$ is constant on each component of $R$.
Consider one arc from $(x,a)$ to $(x,z)$ within such a
component, witnessed by $w$. If $p\in I_m(x,a)$, the chain
$p,x,a,w$ is preferred and hence lexicographically first.
Were $t=m(p,z)\ne x$, the label word of $p,t,z$ would
strictly precede that of $p,x,z$, which equals that of
$p,x,a$. Appending $w$ gives a contradiction. Thus
$I_m(x,a)\subseteq I_m(x,z)$. Paths in both directions
give equality.

Generate a strict order on the component labels by declaring
the two labels on each preferred pair to increase. Each
generator raises the edge rank by one, so the integer order
is a linear extension. When consecutive labels increase they
must do so by a single generator. Suppose the labels of
$p,x,z$ are those of a preferred $p',x',a$. Each label fixes
its lower end, so $p=p'$ and $x=x'$. Now
$p\in I_m(x,a)=I_m(x,z)$, as required. Consecutive labels
are unequal, so the construction works for both conventions
on rises. For unspecified choices take existence over the same
tables $m$.
\end{proof}

It matters that one may relabel. For example take four levels
$\{\ul\},\{a,b\},\{x,y\},\{\uh\}$. Use all edges between successive
levels except $b\cov y$. Give the three maximal chains via
$(b,x)$, $(a,x)$ and $(a,y)$ the label words
$(0,1,1)$, $(0,2,1)$ and $(0,2,2)$, respectively. These are
EC words. The pair $(0,2)$ must rise along $\ul,a,y$ and
must fail to rise along $\ul,a,x$. In this example the tie
between $(a,x)$ and $(a,y)$ can be broken.

\subsection{Breaking ties by changing the choices}\label{sec:tie}

A cycle in $R$ forces a tie for a given table $m$. To force a
tie when we are free to change $m$, we must look one step further.
For $a\cov z$ write
\[
 J_m(a,z)=\{y:z\cov y,\ m(a,y)=z\}.
\]
Within a class of equally labeled edges out of $x$, draw an arc
from $a$ to $b$ if some $z$ covering both satisfies
\begin{equation}\label{eq:essential}
 m(x,z)=a,\qquad J_m(b,z)\setminus J_m(a,z)\ne\varnothing .
\end{equation}
Thus in a three-step interval $[x,y]$ the first choice above
$b$ takes us to $z$, and the first choice from $x$ toward $z$
takes us back to $a$. This is the atom step of
\cite[Definition~5.1(ii), Figure~7]{LS}, read in reverse
for the direction of our arc. Here we additionally require
the choice above $a$ to miss $z$ and combine the witnesses
from different $y$.

\begin{proposition}\label{prop:tight}
Every finite graded poset admitting an EC-labeling admits
an integer one in which edges with different lower ends
have different labels and each label class is strongly
connected by the arcs~\eqref{eq:essential}. In each class
the sets $I_m(x,a)$ are equal.
\end{proposition}

\begin{proof}
Take an integer EC-labeling using as many different labels as
possible. The proof of Proposition~\ref{prop:graphs} requires
no global bounds. Its construction gives one
label per strong component of $R$ and each such component
forces equality. Hence the classes are exactly the components,
and the assertion about $I_m$ follows from the proof of
Theorem~\ref{thm:mixed}.

If a class at $x$ fails the new test, split it in topological
order of its strong components for~\eqref{eq:essential},
preserving all strict comparisons. Only two-step winners
starting at $x$ can change. The second edges of competing
pairs have different lower ends. Thus every two-step interval
still has a strict winner, and distinct chains still have
different words.
Suppose the winner up to $z$ changes from $a$ to $b$. The two
edges from $x$ were tied, and the new order puts $b$ before
$a$. There was no arc from $a$ to $b$. Thus
$J_m(b,z)\subseteq J_m(a,z)$.

In any interval take a new preferred chain. If it contains
$x,b,z$, restore the old winner $a$ for this $z$, leaving
everything else unchanged. The pair ending at $a$ remains
preferred by equality of the incoming sets. The pair starting
at $a$ is preferred by the inclusion of the two $J_m$ sets.
Either test can be omitted at an endpoint. We have mapped the
new preferred chains into the old ones injectively, since
$x,z$ determine the new middle. A lexicographically least
chain exists and is preferred. This proves EC after the split,
contrary to maximality.
\end{proof}

In particular the labeling of Proposition~\ref{prop:tight} has
no ties at $x$ if all two-step endpoints above $x$ are maximal. Changing the table really is necessary.
Delete the top of the left example in \cite[Figure~6]{HS}.
The two upper endpoints $x,y$ then require different winners
among the same two atoms $a,b$. Their first edges cannot be
separated while retaining both choices.

\subsection{One tie on a word ideal}\label{sec:one}

Lacina and Stadnyk's $15$-element example
\cite[Figure~3 and Theorem~3.1]{LS} already separates EC from
CL. Theorem~\ref{thm:mixed} therefore also gives a mixed
realization there, with no ordinary EL-labeling. A different
aspect of the distinction occurs inside $\Qs$. Its ideal of
ranks at most six already contains the obstruction of
Section~\ref{sec:noEL}, yet on this ideal one tie suffices
for EC. The only component of size greater than one in the
certificate consists of the two edges from $\fl{UDH}$ to
$\fl{UDUHD}$ and $\fl{UHDH}$. At $\fl{UDUHDH}$ the first
middle word wins, and at $\fl{UHDUHD}$ the second wins.
Both arcs pass the stronger test~\eqref{eq:essential}. For
the first take $y=\fl{UUDUDHDH}$. The choice above
$\fl{UHDH}$ is $\fl{UDUHDH}$, whereas above $\fl{UDUHD}$
it is $\fl{UUDUDHD}$. For the reverse arc take
$y=\fl{HUHDUHD}$. The choices above $\fl{UDUHD}$ and
$\fl{UHDH}$ are $\fl{UHDUHD}$ and $\fl{HUHDH}$, respectively.
Both incoming sets are empty.
The supplement checks all $6\,201$ two-step intervals and all
$508\,396$ saturated chains, including singletons. The labels
are in \texttt{review/ladder/tied-6.json}. To check the
chains directly run
\begin{center}
\verb|python3 -IB review/blind-ladder/independent.py|
\end{center}

For a bounded example retaining this entire ideal, adjoin a
chain $B_1<\dots<B_7$ with $x<B_i$ exactly when the old
element $x$ has rank less than $i$, and no old element above
a new one. Each old element of rank $i$ gains precisely one new
upper cover, $B_{i+1}$. In particular $B_7$ covers every old
element of rank six. Give every new edge a distinct label preceding the
old labels at its rank. The unique preferred chain to a new
endpoint leaves the old ideal immediately. Any delay would
give a losing pair at the last old edge. The first new edge
is identified by its label and the old prefix by its label
word, so distinct chains still have distinct words.
This proves EC and
hence the mixed property on the $606$-element extension. The
ordinary EL obstruction persists. This extension is an abstract
poset. The certificate for the ideal alone does not decide EC
for the full word interval.

\subsection{Rises given by arcs}\label{sec:arcs}

In Remark~\ref{rem:hybrid} a missing transitive comparison
allows first edges to tie. Here is the general relation between
the labeling conventions. Under the
digraph convention of \cite[Remark~5.14]{BWI} the labels are
vertices of a directed graph with no cycles other than loops.
A pair rises if it is an arc. In each interval the unique
rising chain must beat each competitor by an arc at the first
unequal entry, which must exist. We use the same rule on
rooted intervals for chain-edge labels. The graph is allowed
to change when relabeling. For CC, as for EC, we require
distinct, prefix-free label words and exactly one chain of
topological ascents in each rooted interval. With a total
order on labels the lexicographically first chain then has
all these ascents. This convention matters in the absence
of a grading.

\Needspace{14\baselineskip}
\begin{proposition}\label{prop:arcs}
On a finite bounded poset the following conditions on
chain-edge labels are equivalent for existence, even with
the first chain prescribed in each rooted interval.
\begin{enumerate}
\item A CC-labeling with totally ordered labels.
\item A labeling under the digraph convention.
\item A mixed labeling as in Section~\ref{sec:mixed}.
\item A labeling with an arbitrary relation for rises and
a total order for lexicographic comparison, requiring a
unique rising chain, strictly first, on every rooted interval.
\end{enumerate}
For edge labels replace CC by EC and omit roots. Then all
four are equivalent on finite graded posets, and the first
and last are equivalent on arbitrary finite posets.
\end{proposition}

This is a change of labels. It clarifies the scope of the last
paragraph of \cite[Remark~5.14]{BWI}. The assertion there about
extending the results of the section cannot be read literally
for arbitrary acyclic digraphs. In the diamond of
Remark~\ref{rem:hybrid} both first labels are $a$, contrary
to the analogue of \cite[Lemma~5.3]{BWI} with strict arcs.
There is also a difference at the level of existence.
The graded example of \cite[Figure~3 and Theorem~3.1]{LS}
admits an EC-labeling, hence a CC-labeling, and therefore a
digraph labeling by Proposition~\ref{prop:arcs}. It has no
ordinary CL-labeling, hence no recursive atom ordering.
Thus the implication to recursive atom orders in
\cite[Theorem~5.11]{BWI} and the conversion to integer
CL-labels in \cite[Corollary~5.12]{BWI} require care here.
Both original statements apply to poset labels. For the forward
passage to CC compare the strict first-chain requirement in
\cite[Definition~5.7]{HS} and the preservation of topological
descents in \cite[Propositions~4.6--4.7, Lemma~4.8 and
Remark~4.9]{LS}. We include the argument to keep edge
labels independent of roots and to treat the converse.

\begin{proof}
A topological order after deleting loops gives the last
condition from the second, retaining all arcs as the rise
relation. The third gives the last directly.

Start with the last condition. Even if a proper prefix counts
as earlier, no winning word is a proper prefix of a rival.
Suppose its length is $t$ and the rival is longer. At the
vertex reached by the rival after $t-1$ steps, complete by the
winner to the common endpoint, using the inherited root.
Its next label cannot be larger than the rival's. A smaller one
beats the original winner. An equal one makes the new chain
rising, including at the join. The suffix has length at least
two because its endpoints are not a cover. The new chain is
therefore longer than the original winner, contradicting uniqueness.

For each losing two-step chain the winner to the same endpoint
therefore beats it within the first two entries. Refine each
label $u$ to $(u,x)$, where $x$ is the lower end of the edge,
using any fixed order of lower ends. All these defeats persist,
since the first lower ends agree. Distinct chains now have
distinct words with no prefix relations. Indeed the label
at the last step of a shorter chain would place its rival
one cover below the endpoint. At equal lengths, different
chains differ in a lower end. A least chain for the refined
labels can have no old losing pair, by substitution at that
pair. Hence it is the old winner, and all old winners and
winning pairs are preserved. This proves the first condition.

Conversely start with the first. Each first chain is exactly
the chain of topological ascents, by the same substitution
argument. For $x\cov a$ let $I(x,a)$ collect $p\cov x$ for
which $p,x,a$ wins. For rooted labels use only the predecessor
on the given root, if any, truncating the root at $p$.
If the first chain from $x$ to $w$ starts through $a$, and
$x\cov b\le w$ has the same label out of $x$, then
\[
                         I(x,a)\subseteq I(x,b).
\]
Indeed for $p\in I(x,a)$, prepending $p,x$ to the winner
gives another winner. If $p,x,b$ loses, its replacement wins
within two entries and can be continued to $w$, a contradiction.

Now refine $u$ by appending the lower end (the entire root in
the rooted case), then $|I|$, then $I$ in any fixed order.
Old losing pairs still lose. At a tie in the first position,
the inclusion just proved can only favor the winner, and if
the tie persists its second label was already strictly earlier.
The lower end still excludes equal words and prefixes. Thus
first chains are preserved. To test a rise, read the lower
end of the first label and test membership in the set on the
second. This gives precisely the winning pairs.

For rooted labels put root length first, and for graded edge
labels put lower rank first. These levels agree at corresponding
positions. Draw the arcs between consecutive refined labels on
winning pairs. Each raises the level by one, so transitive
closure gives a strict order with no extra rises. The refined
total order extends it. This proves the mixed condition. Instead,
keep the original arcs and add all strict comparisons within
each level in the refined total order, without taking transitive
closure. This acyclic graph tests rises between levels and
first differences within a level.
\end{proof}

The strict priority assumption matters. In the pentagon take
two internally disjoint chains of lengths two and three and
give all edges distinct labels forming an antichain. Only
the long chain has all its pairs strictly first locally.
It fails to precede the short one globally. Thus in the
nonpure case a local test with incomparable labels cannot
replace the required first chain.

\section{Checking the finite proofs}\label{sec:check}

To recover both supplements from the source archive, run
\verb|python3 anc/extract.py| in its root directory.
The supplement \texttt{first-atoms.zip} contains the word data,
proof terms, checkers and a guide to the declarations. The
command \verb|python3 -IB reproduce.py --finite| checks the
finite certificates without a SAT solver. For $\Qs$ one can
instead generate all constraints directly from the endpoints
and solve anew. Only a replay of our particular proof needs
the selection of $2\,099$ clauses, the variable numbers and
the propagation trace in the supplement.
\begin{itemize}
\item For $\Qs$, \texttt{ra/audit.py} reconstructs the word
order from subsets of positions and checks the references and
common upper bounds. The program \texttt{review/li/check.py}
also constructs its own family of recursive orders. On the
negative side it reconstructs the word comparisons and checks
each propagation step. We found the refutation by satisfiability
search using CaDiCaL~2.1.2 and retained a trace in the
positive-hint fragment of LRAT \cite{LRAT}. For an earlier use
of satisfiability for EL-labels in a prescribed finite alphabet
see \cite[\S8.4]{Rossi}. Here the variables compare atoms and
there is no bound on the label set. In the opposite order,
\texttt{review/dual-second/check.py} counts saturated chains
by first edge, checks the two rise tests and verifies the
seven-word obstruction. There are $15\,860\,823$ chains
over $38\,687$ intervals, including singletons.
\item For $\Qd$, \texttt{review/label-audit/check.py} independently
generates Dyck words. A smaller label order than \eqref{eq:L}
suffices for a second check. Keep the comparisons of the
first edge with every competing edge in each interval, and
the comparisons across desired rises. Take their transitive
closure. This is contained in \eqref{eq:L} and retains all
comparisons used to prove the EL property. Across $18\,952$
closed intervals, including singletons, direct enumeration
checks $2\,728\,033$ saturated chains. The program
\texttt{review/pure-primary/hand.py} checks the deductions
in Section~\ref{sec:hand}.
\end{itemize}

\subsection{Scope of the formal proofs}
For the kernel checks use Lean~4.19.0 and \verb|--full| with the
paths specified in the README. The statements use orders,
covers and chains independently of the certificate formats.
The joint statement \texttt{LexJoint.suite} includes both the
proofs and comparisons with independent formulations.
The following are individual entry points.
\begin{itemize}
\item \texttt{Bridge.suite}, \texttt{Theta.suite} and
\texttt{AnyPath.suite} treat the obstruction by edge count and
the $22$- and $60$-element examples. They include the two
cover tables, recursive orders with a prescribed first chain
in each interval, and the lattice and flag calculations for
the larger example. \texttt{RankEdge.suite} constructs rooted
CL and CC labels from recursive orders and proves the
low-rank criterion in terms of connected prefixes.
The deduction of this criterion from CC in small ranks is
a paper argument.
\texttt{CRRank.suite} compares triple assignments with ER and
arbitrary rise relations. It gives the minimum rank for CR
without ER among finite bounded graded posets and among
finite graded lattices.
\item \texttt{LiExample.suite} starts with the words of $\Qs$.
It covers recursive orders, all first-atom and pair requests,
the missing common cover, the obstruction to \eqref{eq:F}
and nonexistence of EL-labelings under both conventions.
The propagation proof uses $48\,544$ binary resolution steps
with weakening. \texttt{Named.suite} includes the prescribed
first chain and the rooted labels on the word order.
\texttt{ReverseWords.checked} proves \eqref{eq:F} is feasible
in the opposite order, gives EL there and transfers rises
to the original order. It includes a second formulation using
the fourteen letters of the upper word. The seven-word test
concerns the particular witness and is separate.
\item \texttt{DP.Example.combined} covers
Theorem~\ref{thm:criterion}, the orders and EL-labeling of
$\Qd$, failure of priority and exclusion of all totally ordered
labelings. The formal label of an edge is its principal ideal
in \eqref{eq:L}. \texttt{RingCert.suite} gives the two
label-order conclusions and the recursive order for the
$46$-element poset.
\item \texttt{NestedCert.suite} and \texttt{FirstLex.suite}
treat nested incoming sets, preservation of rises and
self-consistency. For the tests with specified two-step
choices see \texttt{EGCert.suite} and
\texttt{RisingExtension.suite}. In particular the latter
checks the mixed convention for a fixed table, under both
notions of rise.
\item \texttt{TieRepair.suite} proves Proposition~\ref{prop:tight}
by minimizing the number of equal pairs and restoring one
middle vertex on each affected chain.
\end{itemize}
Proposition~\ref{prop:arcs} has its own supplement,
\texttt{arc-orders.zip}. Compare \texttt{BWX.requested} with
\texttt{BWX.suite}. In the word certificates the predicate
\texttt{Zone.bounded} expresses finiteness of the domain.
The existence of endpoints is specified separately.
The general graph constructions, their identification with the two tables,
the terminology concerning GRAOs, the running times, and the
computations in
Section~\ref{sec:one} are separate from these Lean statements.
See \texttt{diagrams/check.py} and the directories
\texttt{review/bridge-audit} and \texttt{review/blind-ladder}
for independent finite checks. We do not determine the smallest
examples or whether every Dyck pattern interval has an
EL-labeling.

\Needspace{7\baselineskip}
\section*{Use of artificial intelligence}
\addcontentsline{toc}{section}{Use of artificial intelligence}
OpenAI's GPT-6.3-Astra in Codex was used in developing the
questions, finding examples and proofs, searching the literature,
writing and testing code, formalizing the results and drafting,
translating and revising the manuscript. Separate model runs
performed additional checks. The author has reviewed and understood
the entire manuscript.

\Needspace{6\baselineskip}

\end{document}